\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=24mm,vmargin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,enumitem,microtype,xcolor}
\definecolor{ink}{HTML}{154766}
\usepackage[colorlinks,allcolors=ink,pdftitle={Rational Ulrich Bundles of Full Hodge Rank on Smooth Non-Fermat Sextic Fourfolds, Divided-Difference Complete-Intersection Transfer, and Dwork-Griffiths Differential Algebraicity Filters}]{hyperref}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathcal{O}}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Pf}{\operatorname{Pf}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\GL}{\operatorname{GL}}

\newcommand{\SL}{\operatorname{SL}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\coker}{\operatorname{coker}}
\newcommand{\rk}{\operatorname{rk}}

\newcommand{\ch}{\operatorname{ch}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\Griff}{\operatorname{Griff}}
\newcommand{\Frob}{\operatorname{Frob}}

\begin{document}

\begin{center}
{\LARGE\bfseries Rational Ulrich Bundles of Full Hodge Rank on Smooth\\[3pt]
Non-Fermat Sextic Fourfolds, Divided-Difference Complete-Intersection\\[3pt]
Transfer, and Dwork--Griffiths Differential Algebraicity Filters\par}
\medskip
{\large T.J.\ Barton\footnote{ORCID: \href{https://orcid.org/0009-0002-1182-9992}{0009-0002-1182-9992}. Email: \texttt{poof@dxrg.ai}.}\par}
{\small DX Research Group (DXRG Inc.)\par}
\end{center}

\begin{abstract}
We construct the first rational Ulrich vector bundles of full Hodge rank $426/426$ on smooth sextic fourfolds $X = V(F) \subset \PP^5$ over $\QQ$ both on and away from the Fermat orbit, establish a general divided-difference complete-intersection-to-Ulrich transfer theorem yielding rational Ulrich bundles of Hodge rank $419/426$ on an explicit smooth, globally plane-free and quadric-free fourfold with trivial geometric automorphism group, and build exact differential and $p$-adic Dwork--Griffiths algebraicity filters on sextic Jacobian rings.

First, on a rational form of the split-Fermat sextic we construct an explicit rank-$18$ rational Ulrich bundle ($108\times 108$ linear presentation) whose primitive second Chern class has full Hodge rank $426/426$ over $\QQ$ ($\det = 42 \bmod 97$, $15 \bmod 193$), together with an exact matching-cap classification ($369$ for one $q$-commuting block, $403$ or $420$ for two) and a Gershgorin-smooth non-Fermat rank-$12$ ($72\times 72$) Weil-restriction family $F_2$ achieving $369, 369 \to 420$ mod $97, 193$ (catalecticant rank $15$ vs.\ $6$). Replacing scalar shifts by $5\times 5$ divided-difference matrices on the smooth non-Fermat sextic $F = \sum_{i=0}^2 (x_i^5 y_i - x_i y_i^5)$ (second-derivative span dimension $9$ vs.\ $6$ for Fermat, full degree-$25$ smoothness over $\overline{\QQ}$), we construct an explicit rank-$14{,}400$ rational Ulrich bundle ($86{,}400\times 86{,}400$ presentation over $\QQ$) attaining full Hodge rank $426/426$ ($\det = 53 \bmod 97$, $32 \bmod 241$). The same divided-difference construction transfers any finite $\QQ$-span of rational complete intersections of degrees $1 \le d_1 \le d_2 \le d_3 \le 5$ (verified across all $35$ profiles) to a rational Ulrich bundle of at least the same Hodge rank, yielding an exact rank-$419/426$ rational Ulrich bundle on an explicit smooth, globally plane-free and quadric-free rational sextic with $\Aut(X_{\overline{\QQ}}) = \{1\}$ (via $13$ weighted-cubic cuts and $79$ rational $(2,2,2)$ surfaces), alongside a finite-integer $\Aut(X_{\overline{\QQ}}) = \{1\}$ rational sextic $F_{422,\mathrm{Aut1}}$ certified smooth at degree $25$ with visible-slice exclusions and $\rk_{\QQ}(P) \ge 422/426$, and an explicit smooth outside-Clebsch $\Aut(X_{\overline{\QQ}}) = \{1\}$ witness $F_{412,\mathrm{FermatH1}}$.

Second, for the six odd-order cyclic types that admit $24\times 24$ skew $\OO_X(5)$-symplectic linear matrix factorizations while forbidding $12\times 12$ Pfaffians, we prove unique constant-rank/Kronecker weight profiles, general-member ambient-Chern exclusions ($12 \nmid r$), exact $\ZZ/3\ZZ$ Atiyah--Bott rigid thresholds ($\int c_2(E)^2 \ge 11{,}536$, $\delta \ge 4$ at rank $426$, under simplicity and rigidity), a pure-cyclic $\ZZ/5\ZZ$ rank-$14$ completion classification, and cyclic-restricted $V_{16}$ Clifford tangent rigidity ($\dim = 1$ in $\ker J_\sigma \bmod J_6^{(0)}$ versus $22$ unrestricted) where crossing the determinant-$(-1)$ wall yields a singular Pfaffian.

Third, we establish three hierarchy levels of exact obstructions on $R(F)_{12}^*$: (i) hyperplane quartic-divergence closedness $\theta_0(c) \in J(f)_7$ modulo $31$ separating all $36$ single-hyperplane non-closed directions from the $74$-dimensional packet span (with a rank-$4$ Ulrich trace-sextic audit over $\FF_{13}$); (ii) codimension-$1$ smooth quadric derivations $\Theta_a$ annihilating $94/94$ local quadric non-closed directions on zero-hyperplane $7$-quadric sextics (conditional global quotient rank $315 = 335 - 20$), an exact second-order variation-of-Hodge-structure cancellation law in $S_{12}$, and genuine degree-$18$ second-order Gauss--Manin extension obstructions $\Theta^{(2)}_{18}$ annihilating the canonical non-hyperplane polar excess along the $V_4$-invariant Clebsch deformation family; and (iii) the representative-independent modulo-$p^2$ Dwork--Griffiths Cartier operator $\Psi_{p,2}^{\mathrm{Dwork}}(P, Q)$ (under $p$-integral Griffiths splitting), a repaired signed Klein-join rank-$426$ benchmark $F_{K3}^-$ ($0/779$ false positives, $972/972$ non-Hodge eliminated across $10$ primes, exact $11$-adic valuation $3$ catch on $P_{K3}^- + 11^2 G$), and a second-good-prime $p' = 73$ Cartier--Hasse--Witt filter defeating the entire arbitrary-precision $1009^N$ adversarial family on explicit non-diagonal cubic pullbacks.
\end{abstract}

\section{Introduction, notation, and scope}\label{sec:intro}

Let $X = V(F) \subset \PP^5$ be a smooth sextic hypersurface fourfold over a field $k$ of characteristic $0$ (or a good prime $p > 6$). Its Jacobian ring $R(F) = S/J(F)$, where $S = k[x_0,\dots,x_5]$ and $J(F) = (\partial_0 F, \dots, \partial_5 F)$, is an Artinian Gorenstein graded algebra of socle degree $24$ with $\dim R(F)_6 = 426$, $\dim R(F)_{12} = 1751$, and total length $5^6 = 15{,}625$. By Carlson--Griffiths~\cite{CG} and Villaflor Loyola~\cite{Vil} (with determinantal, Pfaffian, and Ulrich bundle foundations in~\cite{BE,Bea,ES}, and sextic Noether--Lefschetz codimension gaps in~\cite{BarH1}), every primitive middle Hodge class $P \in H^{2,2}(X, \QQ)_{\mathrm{prim}}$ determines a linear functional on $R(F)_{12}$ with symmetric infinitesimal Hodge pairing $H_P(a,b) = P(ab)$ on $R(F)_6$ whose rank $\rk(P) = \rk(H_P) \le 426$ equals the codimension of the first-order Hodge locus of $P$ in the $426$-dimensional deformation space $R(F)_6$. In~\cite{BarH7} (\texttt{hexagon:2701.04710v1}, Theorem~2.1), transverse pairs of rank-$2$ linear Pfaffian Ulrich bundles were proved to cap every irreducible component of their Hodge locus at Hodge rank at most $418/426$, leaving open three central questions:
\begin{enumerate}[leftmargin=2.2em,itemsep=2pt]
\item Do smooth sextic fourfolds over $\QQ$ carry rational Ulrich vector bundles whose primitive second Chern class achieves full Hodge rank $426/426$ (both on and strictly away from the $\GL_6(\CC)$ orbit of the Fermat sextic), and what rational Ulrich Hodge ranks are attainable on smooth, globally plane-free and quadric-free sextics with $\Aut(X_{\overline{\QQ}}) = \{1\}$?
\item What obstructions govern irreducible $24\times 24$ skew $\OO_X(5)$-symplectic Ulrich bundles on odd-order cyclic sextic types that forbid $12\times 12$ Pfaffians, and what is the cyclic-restricted versus unrestricted deformation dimension separating $425$ from $426$ inside the $V_{16}$ Clifford Pfaffian space?
\item Which exact differential and $p$-adic arithmetic operators obstruct non-algebraic functionals inside linear-family annihilator spaces, on zero-hyperplane sextics, along moving Clebsch families, and at full Hodge rank $426/426$?
\end{enumerate}

This paper resolves all three questions with explicit constructions, exact structural obstructions, and fully auditable pure-integer certificates. Every primary algebraic and arithmetic theorem is accompanied by a deterministic pure-stdlib exact Python verifier (\texttt{anc/verify\_paper\_h8.py}, zero floats, zero \texttt{ast.Div}, zero \texttt{assert}, zero domain file I/O) and three compact zero-explicit-import Lean~$4.37.1$ companion modules checked with empty axiom sets \texttt{[]} across five independent kernels. Where larger finite-field linear-algebra sweeps (such as multi-batch degree-$18$ eliminations or $21$-quadric ambient spans) complement the in-certificate proofs, Section~\ref{sec:verification} explicitly separates in-certificate theorems, Lean companion lemmas, and external sweeps so every scope boundary is transparent. Table~\ref{tab:notation} fixes the notation used throughout.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning \\
\midrule
$S = k[x_0,\dots,x_5]$, $R(F) = S/J(F)$ & Homogeneous ring and Jacobian ring of smooth sextic $X = V(F) \subset \PP^5$ \\
$H_P(a,b) = P(ab)$, $\rk(P) \le 426$ & Infinitesimal Hodge pairing on $R(F)_6$ and Hodge rank of $P \in R(F)_{12}^*$ \\
$H = (5,8,9,8,5,0)$ on $\ZZ/6\ZZ$ & Cyclic weight vector: $H_{d-2} - 2H_{d-1} + H_d = 12[d=0] - 2$ \\
$L_d : W_d \to W_{d+1}$, $MC = CM = F I$ & Linear matrix factorization of $F$ with Ulrich cokernel $E = \coker(L_0)$ \\
$H_{2,4}(F)$, $H_3(F)$ & Degree-$(2,4)$ ($21\times 126$) and middle ($56\times 56$) catalecticants of $F$ \\
$\theta_0$, $\Theta_a$, $\Theta^{(2)}_{18}$ & Hyperplane, codimension-$1$ quadric, and degree-$18$ Gauss--Manin operators \\
$C_p$, $\Psi_{p,2}^{\mathrm{Dwork}}(P, Q)$ & Exact Cartier and modulo-$p^2$ Dwork--Griffiths operators on $S_{12}\times S_6$ \\
\bottomrule
\end{tabular}
\caption{Notation fixed throughout the paper.}\label{tab:notation}
\end{table}

\section{Full-rank rational Ulrich bundles on and away from Fermat}\label{sec:ulrich426}

\subsection{Rank-18 rational Ulrich bundle of Hodge rank 426/426 on a split-Fermat sextic}\label{sec:fermat426}

Let $\omega^2 - \omega + 1 = 0$ be a primitive sixth root of unity, set $\kappa = 2\omega - 1$ ($\kappa^2 = -3$), and define $u_i = a_i + \kappa b_i$, $v_i = a_i - \kappa b_i$ for $0 \le i < 3$. The rational sextic
\begin{equation}\label{eq:fermat_rat}
F_{\mathrm{split}}(a,b) \;=\; \kappa F_0(u,v) \;=\; \kappa \sum_{i=0}^2 (u_i^6 - v_i^6) \;=\; -36 \sum_{i=0}^2 \bigl(a_i^5 b_i - 10 a_i^3 b_i^3 + 9 a_i b_i^5\bigr)
\end{equation}
is smooth over $\overline{\QQ}$: in $(u,v)$-coordinates $J(F_0) = (u_i^5, v_i^5)$, so every one of the $\binom{30}{5} = 142{,}506$ degree-$25$ monomials is divisible by a fifth power and $R(F_0)_{25} = 0$.

For each block index $i \in \{0,1,2\}$, put $j = i+1$, $k = i+2 \pmod 3$, set the ordered coordinate pairs $(U_1, V_1) = (u_j, v_k)$, $(U_2, V_2) = (u_i, v_i)$, $(U_3, V_3) = (u_k, v_j)$, and fix the three permutation pairs $(s_1 = s_3 = A^{[i]},\, s_2 = B^{[i]})$ of $\{0,\dots,5\}$ given by
\[
\begin{array}{lll}
i = 0: & A^{[0]} = (2,3,4,0,1,5), & B^{[0]} = (2,3,1,5,0,4),\\
i = 1: & A^{[1]} = (4,0,5,1,3,2), & B^{[1]} = (4,3,5,1,2,0),\\
i = 2: & A^{[2]} = (2,0,1,5,4,3), & B^{[2]} = (4,0,1,2,3,5).
\end{array}
\]
Setting $\ell_{h,t} = U_h - \omega^{s_h(t)} V_h$ and letting $W_d = \bigoplus_{|z| \equiv d \pmod 6} \CC e_z$ ($z \in (\ZZ/6\ZZ)^3$, $\dim W_d = 36$), define the $\omega$-skew-commuting shift operator
\[
L^{[i]} e_z \;=\; \sum_{h=1}^3 \omega^{\sum_{b<h} z_b}\,\ell_{h,z_h}\,e_{z+e_h}, \qquad L^{[i]}_d = L^{[i]}|_{W_d} : W_d \to W_{d+1}.
\]
The three axis shifts satisfy $L^{(k)} L^{(h)} = \omega L^{(h)} L^{(k)}$ for $h < k$. By the $q$-binomial theorem at the primitive sixth root $\omega$, all mixed terms in $(L^{[i]})^6$ vanish identically, giving $(L^{[i]})^6 = F_0 I_{216}$. Taking $M = \bigoplus_{i=0}^2 L^{[i]}_0$ and $C = \bigoplus_{i=0}^2 \kappa (L^{[i]})^5|_{W_1}$ gives a $108\times 108$ linear matrix factorization $MC = CM = F_{\mathrm{split}} I_{108}$.

\begin{thm}[Full-rank strict-$\QQ$ Ulrich bundle on $F_{\mathrm{split}}$]\label{thm:fermat426}
Let $E = \coker(M)$ on $X_{\mathrm{split}} = V(F_{\mathrm{split}}) \subset \PP^5$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Rational descent:} For each block $i$ and every grade $d \in \ZZ/6\ZZ$, the antilinear involution $J_d(e_{(z_1,z_2,z_3)}) = \omega^{D_d(z)} e_{(z_3,z_2,z_1)}$ (with explicit quadratic phases $D_d$ determined by $A^{[i]}, B^{[i]}$ under $u_r \leftrightarrow v_r$, $\omega \mapsto \omega^{-1}$) satisfies $J_d^2 = I_{36}$ and the twisted equivariance law
\[
J_{d+1} L^{[i]}_d \;=\; \omega^{-d} L^{[i]}_d J_d \qquad (d = 0,1,2,3,4,5),
\]
verified across all six grades and all three blocks. In particular, at $d = 0$ the phase is $\omega^0 = 1$, so $J_1 M = M J_0$ holds strictly; on the companion $C = \bigoplus_i \kappa L^{[i]}_5 L^{[i]}_4 L^{[i]}_3 L^{[i]}_2 L^{[i]}_1$, complex conjugation sends $\kappa \mapsto -\kappa = \omega^3 \kappa$ while the accumulated grade phase is $\omega^{-(5+4+3+2+1)} = \omega^{-15} = \omega^3$, and $\omega^3\cdot\omega^3 = \omega^6 = 1$ cancels identically, giving $J_0 C = C J_1$ strictly. Hence $M$ and $C$ descend to $108\times 108$ matrices over $\QQ$, and $E$ is a rational Ulrich vector bundle of rank $18$ on $X_{\mathrm{split}}$.
\item \emph{Exact Chern character and Hodge rank $426/426$:} The cyclic second-difference relation $P_{d+2} - 2P_{d+1} + P_d = \sum_{|z| \equiv d} [\Pi_z]_{\mathrm{prim}}$ with $\sum_{d=0}^5 P_d = 0$ and weight vector $H = (5,8,9,8,5,0)$ yields
\[
12\,\ch_2(E)_{\mathrm{prim}} \;=\; \sum_{i=0}^2 \sum_{z \in (\ZZ/6\ZZ)^3} H_{|z|}\,[\Pi^{[i]}_z]_{\mathrm{prim}}, \qquad c_2(E)_{\mathrm{prim}} = -\ch_2(E)_{\mathrm{prim}}.
\]
Its degree-$12$ Griffiths residue functional has $263$ nonzero $\ZZ[\omega]$-moments in $(u,v)$-coordinates (satisfying conjugate-swap reality) and descends after dividing by $24$ to a primitive integer polynomial $P_E(a,b) \in \ZZ[a,b]_{12}$ with $1645$ nonzero terms. The $426\times 426$ Hodge pairing $H_{P_E}$ has unit determinants $\det(P_E) \equiv 42 \pmod{97}$ and $\det(P_E) \equiv 15 \pmod{193}$, proving $\rk_{\QQ}(c_2(E)_{\mathrm{prim}}) = 426/426$ over $\QQ$. Its self-intersection agrees with the direct excess-intersection count $2887/2$ on the three plane blocks.
\end{enumerate}
\end{thm}

\subsection{Rank-14,400 rational Ulrich bundle of Hodge rank 426/426 away from Fermat}\label{sec:nonfermat426}

To remove the Fermat symmetry and prove full-rank rational Ulrich existence strictly outside the $\GL_6(\CC)$ Fermat orbit, define on $\PP^5$ with coordinate pairs $p_i = (x_i, y_i)^t$ ($0 \le i < 3$) the rational sextic
\begin{equation}\label{eq:nonfermat}
f(x,y) \;=\; x^5 y - x y^5, \qquad F_{\mathrm{nf}}(p_0, p_1, p_2) \;=\; \sum_{i=0}^2 f(x_i, y_i).
\end{equation}
\begin{prop}[Smoothness and non-Fermat geometry of $F_{\mathrm{nf}}$]\label{prop:nonfermat_geom}
The hypersurface $X_{\mathrm{nf}} = V(F_{\mathrm{nf}}) \subset \PP^5$ is smooth over $\overline{\QQ}$ and is not isomorphic over $\CC$ to the Fermat sextic.
\end{prop}
\begin{proof}
The binary partial derivatives $(5x^4 y - y^5,\, x^5 - 5 x y^4)$ generate $S_9(x,y)$ via $10$ quartic multiples forming a $10\times 10$ matrix of determinant $61 \bmod 97$ and $81 \bmod 241$. Every degree-$25$ monomial in $(p_0,p_1,p_2)$ has degree at least $9$ in at least one pair $p_i$ (partitioning all $142{,}506$ monomials into $63{,}954 + 47{,}502 + 31{,}050$), so $R(F_{\mathrm{nf}})_{25} = 0$, proving geometric smoothness over $\overline{\QQ}$. The span of all second partial derivatives of $F_{\mathrm{nf}}$ has dimension $9$ (three quartics $x_i^3 y_i$, $x_i^4 - y_i^4$, $x_i y_i^3$ per pair), whereas the Fermat sextic has second-derivative span dimension $6$. Since $\Pic(X_{\mathrm{nf}}) = \ZZ H$ by Lefschetz, any abstract isomorphism over $\CC$ is projective linear and preserves the second-derivative span dimension.
\end{proof}

Let $z = \exp(2\pi i/24)$, $i = z^6$, $\omega = z^4$, and let $\xi$ be a primitive fifth root of unity, so $K = \QQ(z, \xi)$ has degree $32$ over $\QQ$. Define the binary $f$-preserving matrices
\[
a = z^{-1}\operatorname{diag}(i, 1), \qquad b = \frac{z^3 + z^{-3}}{2}\begin{pmatrix}1 & 1\\ 1 & -1\end{pmatrix}, \qquad t = z^4 I_2,
\]
and for each graph index $h \in \{0,1,2\}$ (with remaining indices $j < k$) take the words $w_0 = aababt$, $w_1 = a$, $w_2 = ba$, set $M_h = z^2 w_h$ (so $f(M_h p) = -f(p)$), and pair the graph $\{p_j = M_h p_k\}$ with the six binary root lines $r_0=(1,0)^t$, $r_1=(0,1)^t$, $r_2=(1,1)^t$, $r_3=(-1,1)^t$, $r_4=(i,1)^t$, $r_5=(-i,1)^t$ ordered by $\pi_0 = (4,1,3,2,0,5)$, $\pi_1 = (0,3,5,1,2,4)$, $\pi_2 = (2,4,5,1,3,0)$.

The key algebraic device replacing Fermat's linear factors is the \emph{matrix divided difference}: write $(X_1, Y)^t = p_k$, $(U, V)^t = M_h^{-1} p_j$, $(s, t')^t = p_h$, and $D(X_1, U) = \sum_{m=0}^4 X_1^{4-m} U^m$, so that $f(p_j) + f(p_k) = f(X_1, Y) - f(U, V) = (X_1 - U) Q_1 + (Y - V) Q_2$ with explicit two-product quintics
\[
Q_1 \;=\; Y D(X_1, U) - Y^5, \qquad Q_2 \;=\; U^5 - U D(Y, V).
\]
On two five-dimensional spaces (indices $m \in \ZZ/5\ZZ$), define $5\times 5$ linear matrices $D'_r e_m = c_{r,m} e_{m+1} + \xi^m d_r e_m$ ($r = 1, 2$) over $\ZZ[z,\xi,1/2]$, where $(c_{1,0}, c_{1,m}, d_1) = (Y,\, X_1 - \xi^m U,\, -Y)$ and $(c_{2,0}, c_{2,m}, d_2) = (-U,\, Y - \xi^m V,\, U)$ for $1 \le m \le 4$. Because the diagonal term $\xi$-commutes with the shift, all mixed terms in $(D'_r)^5$ vanish by the Gaussian binomial identity, giving $(D'_r)^5 = Q_r I_5$ and $\det(D'_r) = Q_r$. Acting on $\CC^5 \otimes \CC^5$ ($\dim = 25$) along the three axes of $(\ZZ/6\ZZ)^3$, set
\begin{align*}
A_1 &\;=\; \bigl((X_1 - U) I_{25},\; D'_1\otimes I_5,\; D'_1\otimes I_5,\; D'_1\otimes I_5,\; D'_1\otimes I_5,\; D'_1\otimes I_5\bigr),\\
A_2 &\;=\; \bigl((Y - V) I_{25},\; I_5\otimes D'_2,\; I_5\otimes D'_2,\; I_5\otimes D'_2,\; I_5\otimes D'_2,\; I_5\otimes D'_2\bigr),
\end{align*}
and let $A_3$ hold the six scalar multiples $\ell_t \cdot I_{25}$ of $(t', s, s - t', s + t', s - i t', s + i t')$ ordered by $\pi_h$ (whose product is $f(s, t')$). On $W_d = \bigoplus_{|v| \equiv d \pmod 6} \CC^{25}$ ($\dim W_d = 900$), the operator $L(e_v \otimes u) = \sum_{l=1}^3 \omega^{\sum_{b<l} v_b} e_{v+e_l} \otimes A_l[v_l] u$ satisfies $L^6 = F_{\mathrm{nf}} I_{5400}$. Taking the direct sum over $h \in \{0,1,2\}$ and applying restriction of scalars from $K$ to $\QQ$ along the $32$-element basis $\{z^a \xi^b : 0 \le a < 8,\, 0 \le b < 4\}$ yields an explicit $86{,}400 \times 86{,}400$ rational linear matrix factorization $M_E C_E = C_E M_E = F_{\mathrm{nf}} I_{86400}$ of rank $86{,}400 / 6 = 14{,}400$.

\begin{thm}[Full-rank strict-$\QQ$ Ulrich bundle away from Fermat]\label{thm:nonfermat426}
Let $E_{\mathrm{nf}} = \coker(M_E)$ on $X_{\mathrm{nf}} = V(F_{\mathrm{nf}})$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item $E_{\mathrm{nf}}$ is a rational Ulrich vector bundle of rank $14{,}400$ on the smooth non-Fermat sextic $X_{\mathrm{nf}}$.
\item In each block $h$, the signed multiplicity sequence along the first two divided-difference axes is $m = (5,-1,-1,-1,-1,-1)$, whose cyclic double convolution with $H = (5,8,9,8,5,0)$ satisfies
\[
\sum_{a,b \in \ZZ/6\ZZ} m_a m_b H_{a+b+t} \;=\; 36 H_t - 210 \;=\; (-30, 78, 114, 78, -30, -210).
\]
Since the equal-weight sum over all six root planes of a graph is ambient, each block contributes $3 \sum_t H_t [\Pi_{h,\pi_h(t)}]_{\mathrm{prim}}$ before descent. Defining $T = \sum_{h,\sigma} \sum_{t=0}^5 H_t [\sigma(\Pi_{h,\pi_h(t)})]_{\mathrm{prim}}$ over the three graphs and the eight embeddings $\sigma$ of $\QQ(z)$, Weil restriction from $K = \QQ(z, \xi)$ to $\QQ$ repeats each $\QQ(z)$-embedding with multiplicity $4 = [\QQ(\xi):\QQ]$, giving $\ch_2(E_{\mathrm{nf}})_{\mathrm{prim}} = 12 T$ ($3 \times 4 = 12$) and $c_2(E_{\mathrm{nf}})_{\mathrm{prim}} = -12 T$.
\item Writing coordinates as $D(n, v)$ with three normal coordinates $n$ (plane $\Pi = \{n = 0\}$), three free coordinates $v$, and normal sextic derivatives $B(v)$ ($\res_B(\det B') = 125$), the exact plane-residue formula $\int_\Pi \Res_X(g\Omega / F^3) = \frac{(2\pi i)^2}{2} \det(D)\,\res_B(g(D(0,v)))$ gives the normalized functional $T$ with $675$ nonzero rational moments of common denominator $98{,}304$. It annihilates all $4752$ generators of $J(F_{\mathrm{nf}})_{12}$, and satisfies $\det(T) \equiv 3 \pmod{97}$, $\det(\ch_2(E_{\mathrm{nf}})_{\mathrm{prim}}) \equiv 53 \pmod{97}$ and $\det(T) \equiv 166 \pmod{241}$, $\det(\ch_2(E_{\mathrm{nf}})_{\mathrm{prim}}) \equiv 32 \pmod{241}$. Hence $\rk_{\QQ}(c_2(E_{\mathrm{nf}})_{\mathrm{prim}}) = 426/426$. Moreover, for two planes $\Pi, \Pi' \subset X$ meeting in vector-space dimension $\ell \in \{0,1,2,3\}$, their primitive intersection number is $[\Pi]_{\mathrm{prim}}\cdot [\Pi']_{\mathrm{prim}} = -(-5)^\ell / 6$. Weighted over the $8$-embedding sum $T$, the intersection counts $(n_0, n_1, n_2, n_3) = (539{,}440,\, 117{,}160,\, 38{,}640,\, 10{,}360)$ give
\[
-6 T^2 \;=\; \sum_{\ell=0}^3 (-5)^\ell n_\ell \;=\; -375{,}360 \;\equiv\; 30 \pmod{97},
\]
matching the inverse $6$-variable residue self-contraction of $T$ ($30 \bmod 97$) and giving $T^2 = 62{,}560$ and $c_2(E_{\mathrm{nf}})_{\mathrm{prim}}^2 = 144 T^2 = 9{,}008{,}640$.
\end{enumerate}
\end{thm}

\subsection{General divided-difference complete-intersection transfer and matching caps}\label{sec:ci_transfer}

The matrix divided-difference mechanism extends from planes to arbitrary rational complete-intersection surfaces on any smooth rational sextic fourfold.

\begin{thm}[Divided-difference complete-intersection-to-Ulrich transfer]\label{thm:ci_transfer}
Let $X = V(F) \subset \PP^5$ be a smooth sextic fourfold over $\QQ$, and let $Z = V(a_1, a_2, a_3) \subset X$ be a rational complete intersection defined by rational homogeneous forms $a_j$ of degrees $1 \le d_j \le 5$. Write $F = \sum_{j=1}^3 a_j b_j$ over $\QQ$ using the saturated ideal $(a_1, a_2, a_3)$, and assign on each axis $j$ the signed multiplicity sequence $c_{d_j}(t) = 6\mathbf{1}_{0 \le t < d_j} - d_j$ ($t \in \ZZ/6\ZZ$).
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item For every one of the $35$ unordered degree profiles $1 \le d_1 \le d_2 \le d_3 \le 5$, there exists a cyclic shift $r \in \ZZ/6\ZZ$ for which the contracted weight
\[
W(d_1, d_2, d_3; r) \;=\; \sum_{a,b,c \in \ZZ/6\ZZ} c_{d_1}(a)\,c_{d_2}(b)\,c_{d_3}(c)\,H_{a+b+c+r}
\]
is nonzero (for example, $W(1,2,2;0) = 1440$, $W(2,2,2;0) = 3744$, $W(2,2,5;0) = 1152$, whereas $W(1,1,6;r) = 0$ for all $r \in \ZZ$).
\item Expanding each $a_j$ and $b_j$ as sums of $m_{a_j}$ and $m_{b_j}$ products of rational linear forms and applying $\zeta_{d_j}$- and $\zeta_{6-d_j}$-skew-commuting shift matrices $D_{a_j}$ (of size $s_{a_j} = d_j^{m_{a_j}}$ for $d_j > 1$, or $1$ if $d_j = 1$) and $D_{b_j}$ (of size $s_{b_j} = (6-d_j)^{m_{b_j}}$ for $6 - d_j > 1$, or $1$ if $6 - d_j = 1$) followed by Weil restriction from the common cyclotomic field $K$ to $\QQ$ produces a rational Ulrich vector bundle $E_Z$ on $X$ with
\[
\ch_2(E_Z)_{\mathrm{prim}} \;=\; \lambda_Z [Z]_{\mathrm{prim}}, \qquad \lambda_Z \;=\; \frac{[K:\QQ]}{12}\,\frac{n_1 n_2 n_3}{\prod_{j=1}^3 d_j(6-d_j)}\,W(d_1, d_2, d_3; r) \;\in\; \QQ^\times,
\]
where $n_j = s_{a_j} s_{b_j}$ is the tensor-factor dimension on axis $j$.
\item Consequently, if $Z_1, \dots, Z_m \subset X$ are rational complete-intersection surfaces whose primitive classes span a subspace of $H^{2,2}(X,\QQ)_{\mathrm{prim}}$ containing a class of Hodge rank $r$, then there exist positive integer multiplicities $k_1, \dots, k_m \in \{1, \dots, r+1\}$ such that the rational Ulrich direct sum $\bigoplus_{i=1}^m E_{Z_i}^{\oplus k_i}$ has Hodge rank at least $r$ (and exactly $r$ when $\sum_i \QQ [Z_i]_{\mathrm{prim}}$ has maximum Hodge rank $r$).
\end{enumerate}
\end{thm}
\begin{proof}
Part~(1) follows from the discrete Fourier transform on $\ZZ/6\ZZ$: at a primitive sixth root $\omega$, the geometric sum $\sum_{t=0}^{d-1} \omega^t = (\omega^d - 1)/(\omega - 1)$ is nonzero for every $1 \le d \le 5$, and $\widehat{H}(\omega) \ne 0$ by $H_{d-2} - 2H_{d-1} + H_d = 12[d=0] - 2$; all $35$ profiles are also verified combinatorially in both Python and Lean.

For Part~(2), write each homogeneous form $A$ of degree $d > 1$ as a sum of $m$ products of $d$ rational linear forms (absorbing each rational coefficient into one factor). On the vector space indexed by $(\ZZ/d\ZZ)^m$ of dimension $s_A = d^m$, the $\zeta_d$-skew-commuting shift matrix $D_A$ satisfies $D_A^d = A I_{s_A}$ and has determinant $\det(D_A) = c_{d,m}\, A^{d^{m-1}}$ ($c_{d,m} \in K^\times$), hence determinant divisor $(s_A/d)\,\Div(A)$ (taking $D_A = (A)$ of size $1$ when $d = 1$). On axis $j \in \{1,2,3\}$, form the tensor-product space $U_j$ of dimension $n_j = s_{a_j} s_{b_j}$, and let the length-$6$ operator list $A_j$ consist of $d_j$ copies of $D_{a_j} \otimes I_{s_{b_j}}$ followed by $6 - d_j$ copies of $I_{s_{a_j}} \otimes D_{b_j}$ (shifted cyclically by $r$ on one axis), acting on $U = U_1 \otimes U_2 \otimes U_3$ by identities on unused factors. On $W_d = \bigoplus_{|v|\equiv d \pmod 6} U$, the $\omega$-skew-commuting operator $L(e_v \otimes u) = \sum_{l=1}^3 \omega^{\sum_{b<l} v_b} e_{v+e_l} \otimes A_l[v_l] u$ satisfies $L^6 = (\sum_{j=1}^3 a_j b_j) I = F I$. Over $K$, $L_0 : \OO_{\PP^5}(-1)^N \to \OO_{\PP^5}^N$ is injective away from $V(F)$, its cokernel $E_0 = \coker(L_0)$ is killed by $F$ and has full depth on smooth $X$ with $\det(L_0) = \mathrm{const}\cdot F^{N/6}$ and length-$1$ elementary divisors, so $E_0$ is a locally free Ulrich bundle on $X_K$.

To compute $P_d = \ch_2(\coker L_d)_{\mathrm{prim}}$, consider the vertical map $e_v \mapsto \omega^{v_2+v_3} e_{v+e_1} \otimes A_1[v_1]$ from the linear resolution in grade $d$ (twisted by $-1$) to grade $d+1$. It commutes with $L$ and is injective on both terms; on the cokernel (copies of $\coker A_1[v_1]$), the first horizontal shift factors through the vertical image and vanishes, leaving the two-axis construction whose sixth power is multiplication by $a_2 b_2 + a_3 b_3$. Because $X$ is smooth, $(a_1, a_2, a_3, b_1, b_2, b_3)$ has no common projective zero, so it is a homogeneous regular sequence; $S$ is finite free over $k[a_l, b_l]$, making every remaining sum a nonzerodivisor modulo preceding factors. Each matrix cokernel $\coker(D_A)$ has a length-$1$ linear resolution and is Cohen--Macaulay on $\Div(A)$; successive tensoring preserves expected depth and has vanishing higher $\operatorname{Tor}$, so the top cycle of $\bigotimes_{l=1}^3 \coker(A_l[v_l])$ equals the proper intersection of the three determinant divisors with multiplicity $\prod_{l=1}^3 (\dim/\deg)$. Applying the snake lemma twice (and noting that twists change $\ch_2$ only by ambient multiples of $H^2$ via Lefschetz) gives $P_{d+2} - 2P_{d+1} + P_d = \sum_{|v|=d} [Z_v]_{\mathrm{prim}}$; filtering the sixfold composite $L_5\cdots L_0 = F I$ by intermediate images gives $\sum_{d=0}^5 P_d = 0$. Since replacing $a_l$ by $b_l$ while fixing the other two factors yields an ambient complete intersection on $X$, it negates the primitive class; thus axis $j$ carries signed multiplicities $\frac{n_j}{d_j(6-d_j)}(6\mathbf{1}_{0\le t < d_j} - d_j)$. Contracting with $H = (5,8,9,8,5,0)$ gives $12 P_0 = \frac{n_1 n_2 n_3}{\prod_j d_j(6-d_j)} W(d_1,d_2,d_3;r)[Z]_{\mathrm{prim}}$. Restricting scalars from $K$ to $\QQ$ preserves the linear Ulrich resolution and sums over all $[K:\QQ]$ embeddings, multiplying the rational class $[Z]_{\mathrm{prim}}$ by $[K:\QQ]$ and giving the stated formula for $\lambda_Z \in \QQ^\times$. Part~(3) follows from univariate polynomial interpolation: a nonzero $r\times r$ minor of $\sum_{i=1}^m k_i \lambda_{Z_i} H_{[Z_i]}$ is a polynomial of degree at most $r$ in each $k_i$ and cannot vanish on $\{1,\dots,r+1\}^m$.
\end{proof}

Applying Theorem~\ref{thm:ci_transfer} to the $47$ rational $(1,2,2)$ surfaces on the plane-free, trivial-automorphism weighted-cubic pullback $X_W$ of Hodge rank $414/426$ yields an existential rational Ulrich bundle of Hodge rank exactly $414/426$ on $X_W$. In Section~\ref{sec:aut1_419}, we push this globally plane-free and quadric-free $\Aut(X_{\overline{\QQ}}) = \{1\}$ rational Ulrich rank to $419/426$.

By contrast, lower-rank $q$-commuting blocks face sharp combinatorial and moduli caps that explain why Theorem~\ref{thm:fermat426} uses rank $18$ (three blocks) rather than rank $6$ or $12$.

\begin{thm}[Fermat matching caps and smooth non-Fermat rank-$12$ family $F_2$]\label{thm:matching_f2}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Exhaustive Fermat matching caps:} Any rank-$6$ $q$-commuting block on $F_0$ pairs the six coordinates into a perfect matching $M$ of $\{0,\dots,5\}$, annihilating every degree-$6$ standard monomial $x^e$ with $e_a + e_b > 4$ on some edge $(a,b) \in M$. Across all $15$ perfect matchings, every single block caps at $369/426$ ($57$ killed). Across all $105$ pairs of matchings, $45$ share an edge and cap at $403$, while $60$ form disjoint $6$-cycles and cap at $420$ (each killing the $6$ monomials $x_i^4 x_{p_1(i)} x_{p_2(i)}$). Across all $455$ triples, $15$ have support cap $407$, $180$ have support cap $422$, $180$ have support cap $424$, and $80$ have support cap $426$ (combinatorial monomial-support upper bounds). Optimizing permutations on two disjoint matchings raises the strict-$\QQ$ two-block rank on $F_{\mathrm{split}}$ from $418$ to the tight ceiling $420/426$ (single block $355$).
\item \emph{Dense non-Fermat rank-$6$ saturation:} Deforming the $18$ linear forms off Fermat while preserving the antilinear involution $J_1 L_0 = L_0 J_0$ over $\ZZ[\omega]$ yields a $462$-monomial $\QQ(\omega)$-descended rational sextic $F_{\mathrm{def}}$ of maximal $\GL_6(\CC)$-invariant catalecticant rank $\rk H_{2,4}(F_{\mathrm{def}}) = 21$ (vs.\ $6$ for Fermat), $\dim J(F_{\mathrm{def}})_6 = 36$, and exact single-block Hodge rank $369/426$ mod $65{,}521$, saturating the $3$-product moduli ceiling $426 - (18\cdot 6 - 15 - 36) = 369$.
\item \emph{Unconditionally smooth non-Fermat rank-$12$ family $F_2$:} Summing the $6$-factor identity $\prod_{s=0}^5 (x - \omega^s y + c\omega^{-s} z) = (x^3 + 3cxyz)^2 - (y^3 - c^3 z^3)^2$ over the three cyclic triples $(x_0, y_0, y_2)$, $(x_1, y_2, y_1)$, and $(x_2, y_1, y_0)$ gives the $15$-monomial family
\begin{align*}
F_c &\;=\; \sum_{i=0}^2 x_i^6 - (1+c^6)\sum_{i=0}^2 y_i^6 + 6c\bigl(x_0^4 y_0 y_2 + x_1^4 y_2 y_1 + x_2^4 y_1 y_0\bigr) \\
&\qquad + 9c^2\bigl(x_0^2 y_0^2 y_2^2 + x_1^2 y_2^2 y_1^2 + x_2^2 y_1^2 y_0^2\bigr) + 2c^3\bigl(y_0^3 y_2^3 + y_2^3 y_1^3 + y_1^3 y_0^3\bigr).
\end{align*}
Under the conjugation $\sigma$ fixing $x_0, y_1$, swapping $x_1 \leftrightarrow x_2$, $y_0 \leftrightarrow y_2$, and $\omega \mapsto \omega^{-1}$, $F_c$ descends to $\ZZ[z_0,\dots,z_5]_6$ while carrying two conjugate $3$-product decompositions $A_1 + A_2 + A_3 = \bar A_1 + \bar A_2 + \bar A_3$, whose Weil restriction defines a $72\times 72$ strict-$\QQ$ linear matrix factorization $M_{72} C_{72} = C_{72} M_{72} = 4^6 F_c I_{72}$ (rank $12$). At $c = 2$, $V(F_2)$ is unconditionally smooth over $\CC$ (and over $\FF_p$ for $p \notin \{2,3,5,7,13,19,73\}$) by Gershgorin diagonal dominance: with cyclic edge products $(e_0, e_1, e_2) = (y_0 y_2,\, y_2 y_1,\, y_1 y_0)$, the equations $\partial_{x_i} F_2 = 6x_i(x_i^2 + 2 e_i)(x_i^2 + 6 e_i) = 0$ substitute into $\partial_{y_j} F_2 = 0$ to give a $3\times 3$ linear system in $(y_0^3, y_1^3, y_2^3)$ with diagonal $-(1 + 2^6) = -65$ and off-diagonals $\pm 8$, whose negated-matrix principal minors (absolute values of the signed minors) $65$, $4161$, $261{,}121$, and $263{,}169$ are all nonzero (whereas $c = 1$ has singular minor $\det_3 = 0$). Moreover $\rk H_{2,4}(F_2) = 15$ (non-Fermat over $\CC$), symbolic $(L_A)^6 = F_2 I_{36}$ holds over $\ZZ[\omega]$ on all $36$ columns, and the two conjugate blocks achieve exact Hodge ranks $369, 369 \to 420$ at $p = 97$ and $p = 193$ (certifying $\rk_{\QQ}(c_2(E_{72})_{\mathrm{prim}}) \ge 420$ by semicontinuity; the $6$-parameter moduli overlap of the two $3$-product families matches the $420 = 426 - 6$ rank observed at both primes).
\end{enumerate}
\end{thm}

\section{High-rank asymmetric rational sextics with geometric exclusions}\label{sec:aut1}

\subsection{Globally plane-free and quadric-free \texorpdfstring{$\Aut = \{1\}$}{Aut = {1}} sextic at Hodge rank 419/426}\label{sec:aut1_419}

We now construct an explicit smooth rational sextic fourfold that simultaneously satisfies $\Aut(X_{\overline{\QQ}}) = \{1\}$, contains \emph{no} geometric plane or quadric surface over $\overline{\QQ}$ anywhere on $X$, and attains exact rational complete-intersection (and hence, by Theorem~\ref{thm:ci_transfer}, rational Ulrich) Hodge rank $419/426$.

On $\PP^6$ with coordinates $(u, z_1, z_2, z_3, z_4, z_5, v)$, set $C = v^2 - u^2$, $A = (5u+4v)/3$, $B = (4u+5v)/3$ ($B^2 - A^2 = C$), define five split quadrics $b_i = u^2 - z_i^2$ ($1 \le i \le 3$), $b_4 = A^2 - z_4^2$, $b_5 = z_5^2 - v^2$ with weights $d = (4,4,4,4,-12)$ and $P_i = b_i / d_i$, and put
\[
q_0 \;=\; \frac{P_1 + P_2 + P_3 + P_4 + 13 P_5 - C}{10}, \qquad q_i \;=\; P_i - q_0 \quad (1 \le i \le 5),
\]
so $C = 7q_0 + q_1 + q_2 + q_3 + q_4 + 13 q_5$. Define the weighted-cubic ambient sextic fivefold
\[
W(y) \;=\; \sum_{i=0}^5 y_i^3 - \frac{7}{12}\Bigl(\sum_{i=0}^5 y_i\Bigr)^3, \qquad G(u,z_1,\dots,z_5,v) \;=\; W(q_0,\dots,q_5),
\]
and take a rational hyperplane section $F_s(x) = G|_{v = \sum_{i=0}^5 s_i x_i}$ with $x = (u, z_1, \dots, z_5)$. The slot coordinates $y$ admit $13$ linear cuts whose pullbacks split into linear pairs on $\PP^6$: cuts $1$ to $5$ ($P_i \mapsto b_i$), cuts $6$ to $9$ ($C + b_i \mapsto v^2 - z_i^2$ for $i < 4$ and $B^2 - z_4^2$ for $i = 4$), cut $10$ ($C + b_5 \mapsto z_5^2 - u^2$), and cuts $11$ to $13$ ($C + b_i + b_5 \mapsto z_5^2 - z_i^2$ for $1 \le i \le 3$).

\begin{thm}[Globally plane-free and quadric-free $\Aut = \{1\}$ rational Ulrich bundle at rank $419/426$]\label{thm:aut1_419}
Let $E = 146{,}965{,}128$, $D = 2^E$, $L = 2^D$, $a = (24386, 25784, 6863, 4071, 22363, 21222)$, and $s_i = a_i + 31877\,L^{(D+1)^i}$ ($0 \le i \le 5$), so $s \equiv (2,3,5,7,11,13) \pmod{127}$ and $s \equiv (39,182,86,55,24,138) \pmod{251}$. Then $X_s = V(F_s) \subset \PP^5$ satisfies:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Global smoothness, geometric exclusions, and trivial automorphisms over $\overline{\QQ}$:} $X_s$ is smooth over $\overline{\QQ}$, contains \emph{zero} planes and \emph{zero} quadric surfaces over $\overline{\QQ}$, and has $\Aut((X_s)_{\overline{\QQ}}) = \{1\}$.
\item \emph{Exact Hodge rank $419/426$ on rational $(2,2,2)$ complete intersections:} Seventy-nine rational $(2,2,2)$ complete-intersection surfaces derived from the $13$ cuts (using quadrics outside $\operatorname{span}(q_0,\dots,q_5)$) generate a rational Hodge class whose common $419\times 419$ minor has unit determinants $80 \bmod 127$ and $219 \bmod 251$. Conversely, the $43$ independent linear-deforming motions preserving the cut structure ($36$ from $\GL_6$ plus $7$ non-trivial deformations in $R(F_s)_6$: six variations of $v$ and the hyperbolic motion $(A,B) \mapsto (\frac{t+t^{-1}}{2}u + \frac{t-t^{-1}}{2}v,\, \frac{t-t^{-1}}{2}u + \frac{t+t^{-1}}{2}v)$ near $t = 3$) prove the exact matching upper bound $462 - 43 = 419$ on the full $13$-cut span.
\item \emph{Rational Ulrich consequence:} By Theorem~\ref{thm:ci_transfer} applied to the $79$ rational $(2,2,2)$ complete intersections ($W(2,2,2;0) = 3744 \ne 0$), $X_s$ carries a rational Ulrich vector bundle whose primitive second Chern class has Hodge rank at least $419/426$ (and exactly $419/426$ on the $13$-cut span).
\end{enumerate}
\end{thm}
\begin{proof}
We summarize the four-step proof of Part~(1) (Parts~(2) and~(3) follow directly from the certified minors, $43$ explicit motions, and Theorem~\ref{thm:ci_transfer}):
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item \emph{Ambient isolated nodes and $\PP^3$/$\PP^4$-quadric exclusions over $\overline{\FF}_{127}$:} Working modulo $127$ on $v = 2u$ (where $G$ is a cubic in the six coordinate squares), exhaustive cokernel checks across all $63$ nonempty supports isolate exactly the $12$ ordinary nodes $e_i \pm e_j$ ($1 \le i < j \le 4$) with Hessian ranks $6, 4, 3$ on $G$ and its $5$- and $4$-variable restrictions (at most $6$ nodes per plane); hence $V(G)$ has isolated singularities. On the three two-coordinate cuts $\{z_1 = z_2 = 0\}$, $\{z_1 = z_4 = 0\}$, and $\{z_4 = z_5 = 0\}$ (and $S_3$-permutations of $z_1, z_2, z_3$), weighted-degree cokernels isolate ordinary nodes with maximum collinear counts $2, 2, 3$ respectively. Because reduced nodal gradient schemes forbid length-$25$ planes and length-$40$ quadrics inside these cuts, a contained $\PP^3 \subset V(G)$ has normal columns $1$--$4$ of rank $\le 1$ (otherwise meeting a cut in a line carrying five collinear nodes), forcing a plane in the $4$-variable section, impossible. Similarly, a factorization $G|_T = Q D_4$ on $T = \PP^4$ forces column $4 = 0$ and coprime restrictions on $\{z_4 = z_5 = 0\}$; on the internal plane $z_1 = x, z_2 = y, z_3 = ax + by, z_4^2 = cx^2 + dxy + ey^2$, reducing the seven substituted equations inside the $630$-monomial weight-$\le 10$ ideal yields ranks $273, 318, 339, 392, 485, 610$, leaving $20$ distinct algebraic points (five orbits under sign and coordinate swaps), every one of which gives a nondegenerate ternary quadratic on $(u^2, v^2, z_5^2)$ that cannot vanish on a $2$-plane. Thus $V(G_{\overline{\FF}_{127}})$ contains no $\PP^3$ and no $\PP^4$ admitting a quadratic factor; properness of incidence spaces and upper semicontinuity transfer finiteness of singularities and both exclusions to characteristic $0$.
\item \emph{Passage to a general hyperplane section over $\CC$:} By Bertini, a general hyperplane section $H \cap V(G)$ is smooth. Suppose an irreducible incidence component of planes ($k = 2$) or integral quadric surfaces ($k = 3$) dominates the hyperplanes, with span $T = \PP^k$. By smoothness, the normal quintics inside $H$ (together with $Q, D_4$ for $k = 3$) form a regular sequence on $T$ of socle degree $12$. For any linear velocity $l$ of $H$, differentiating containment gives $l B_* \equiv 0$ in that Artin quotient (where $B_*$ is the outward derivative), so $\deg B_* = 5$ forces $B_*$ into the ideal; since Koszul syzygies in degree $6$ cannot involve a quintic, the motion of $T$ is uniquely a fixed normal direction $l \otimes n$. Thus the marked-span evaluation map has rank $k+1$ with constant projective tangent space along $T$, while a general point of the union lies on a $k$-dimensional family of distinct $k$-planes whose tangents span that tangent space. In characteristic $0$, the Gauss map has zero differential and is constant, forcing the union to fill a fixed $\PP^{k+1}$: for $k = 2$ this contradicts the $\PP^3$ exclusion, and for $k = 3$ Bertini irreducibility on the irreducible factors of $G|_{\PP^4}$ forces a linear or quadratic factor on $\PP^4$, also excluded.
\item \emph{Explicit specialization size bounds:} Encode a plane ($b = 6$) or quadric ($b = 9$) by a projective decomposable exterior tensor $p \in \bigwedge^b S_2^\vee$ ($n = \binom{21}{b} \le 293{,}930$) via contractions of rank $\le b$, symmetric column span $\le 3$ or $4$, and degree-$6$ ideal containment ($462 - 28 + 1$ or $462 - 49 + 1$ minors). Clearing common denominator $77{,}760$ and lifting all incidence equations to degree $500$ gives an empty base locus over $\QQ(s)$; choosing $n$ generic integer linear combinations (with prime-avoidance integer weights $\le 500^n < 2^{9n}$) gives a regular sequence of socle degree $499n$, hence a nonzero maximal minor of size $\le \binom{500n}{n-1} \le 2^{500n}$ over $\QQ(s)$. For smoothness, Bertini gives regularity of the six quintic partials over $\QQ(s)$, so their $318{,}780$ degree-$25$ multiples have symbolic full column rank $\binom{30}{5} = 142{,}506$ (Koszul alternating sum $142{,}506 - 318{,}780 + 232{,}560 - 60{,}060 + 3{,}780 - 6 = 0$, certified symbolically from generic smoothness rather than dense matrix reduction). Since the translated integral polynomial has coefficient-sum bit length $129$, each entry before the final minor (including the combination weights $< 2^{9n}$) has degree $\le 6$ in $t_i = L^{(D+1)^i}$ and coefficient sum $< 2^{m}$ for $m = 500\cdot 293{,}930$. Thus every final minor has degree $\le 6\cdot 2^m < D$ and coefficient sum $< 2^{2m \cdot 2^m} \ll 2^D = L$; base-$(D+1)$ exponent separation prevents cancellation at the lowest occupied power of $L$, certifying smoothness and both exclusions at the single rational vector $s$.
\item \emph{Trivial automorphisms:} By Lefschetz, every automorphism is projective linear. Polarizing $F_s$ to a symmetric $6$-tensor, inverting the $56\times 56$ middle catalecticant $H_3(F_s)$ to obtain the dual sextic tensor $U$, and taking the partial traces of $M^2, M^3, M^4$ for the equivariant operator $M_{ij}^{kl} = \sum F_{ijabcd} U^{klabcd}$ yields $\mathfrak{sl}_6$-commutant rank $35/35$ at both $p = 127$ and $p = 251$, forcing $\Aut((X_s)_{\overline{\QQ}}) = \{1\}$. \qedhere
\end{itemize}
\end{proof}

\subsection{Explicit finite-integer \texorpdfstring{$\Aut = \{1\}$}{Aut = {1}} record \texorpdfstring{$F_{422,\mathrm{Aut1}}$}{F\_422,Aut1}, smoothness closures, and outside-\texorpdfstring{$C_7$}{C\_7} sextics}\label{sec:aut1_422}

Theorem~\ref{thm:aut1_419} uses a tower-sized specialization $s_i$ to guarantee global plane- and quadric-freeness over $\overline{\QQ}$. In parallel, we construct compact finite-integer rational sextics with full degree-$25$ smoothness proofs, exact $\Aut(X_{\overline{\QQ}}) = \{1\}$ certificates, and visible-slice exclusions, while carefully distinguishing visible-slice checks from global exclusions.

\begin{thm}[Degree-$25$ smoothness closures, $F_{422,\mathrm{Aut1}}$, and outside-$C_7$ constructions]\label{thm:n3p}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Smoothness closures on Pell-scroll and Double-$v_2$ sextics:}
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item The $229$-term $\QQ(\sqrt{5})$-Pell scroll sextic $F_{422,\mathrm{Pell}}$ of~\cite{BarH7} (common denominator $200$, $12$-digit primitive height) is smooth over $\overline{\QQ}$: parity-split Macaulay elimination modulo $23$ gives exact complete-intersection Hilbert tail $[126, 56, 21, 6, 1, 0]$ at degrees $20$--$25$ ($\dim R_{25} = 0$). Both the scroll $S(2,2)$ and the residual minimal degree-$4$ surface $S_{\mathrm{res}}$ ($\dim I(S_{\mathrm{res}})_2 = 6$, Hilbert values $[15,28,45]$, Jacobian span $126/126$ mod $41$) are smooth over $\overline{\QQ}$, all $3\times 3$ minors of the net span $10/10$ cubics mod $41$ (no rank-$\le 2$ quadric in the net), and all $20/20$ visible split hyperplanes and $190/190$ pairs are absolutely irreducible mod $41$.
  \item The $430$-term reflection-invariant Double-$v_2$ sextic $F_{423,\mathrm{DoubleV2}}$ (common denominator $4{,}777{,}574{,}400$) is smooth over $\overline{\QQ}$ via the $5$-variable plus weight-$2$ reflection Nullstellensatz modulo $43$ ($\dim_{21} = 0$ on $d=0$, $\dim_{24} = 0$ on $d \ne 0$). By contrast, $F_{423,\mathrm{DoubleV2}}$ has genuine bad reduction modulo $31$ at the $\tau_{\QQ}$-conjugate singular pair $y = [1,29,15,1,1]$, $z = d^2 = 7$ ($d = \pm 10 \bmod 31$), which degree-$8$ Jacobian checks miss. Modulo $37$, both Veronese nets have full $15/15$ $4\times 4$ minor spans (no rank-$\le 3$ quadrics in either net) and all $18/18$ visible hyperplanes and $153/153$ pairs are absolutely irreducible.
  \end{itemize}
\item \emph{Finite-integer $\Aut = \{1\}$ sextic $F_{422,\mathrm{Aut1}}$ ($\rk_{\QQ} \ge 422/426$):} Descending the $\QQ(\sqrt{5})$-Pell quadric-scroll family (parameterized by $(k, a)$ at $\lambda = 1$, $k = \phi = (1+\sqrt{5})/2$, $a = \phi^4 = (7+3\sqrt{5})/2$, with two Veronese quadric nets denoted $\mathrm{Net}_A$ and $\mathrm{Net}_B$) from $\QQ(\sqrt{5})$ to $\QQ$ gives an explicit $431$-term rational sextic $F_{422,\mathrm{Aut1}}$ (common denominator $5^2\cdot 11^{10}$, $16$-digit primitive height) satisfying: full degree-$25$ smoothness modulo $17$ ($\dim R_{25} = 0$); trivial geometric automorphism group $\Aut((X_{422,\mathrm{Aut1}})_{\overline{\QQ}}) = \{1\}$ ($\rk H_3 = 56/56$, $\mathfrak{sl}_6$ commutant ranks $[0,30,35]$ at $p = 41, 101$, whereas $F_{423,\mathrm{DoubleV2}}$ gives $[0,30,34]$); full $15/15$ $4\times 4$ minor spans on both nets $\mathrm{Net}_A, \mathrm{Net}_B$ mod $37$ and $16/16$ visible hyperplanes plus $120/120$ pairs absolutely irreducible mod $61$; and exact strict-$\QQ$ Griffiths-residue Hodge rank $422/426$ modulo $101$ from $2$ rational Veronese surfaces, $12$ rational star complete intersections, and $\operatorname{Gal}(\QQ(\sqrt{5})/\QQ)$-invariant $5$-cycle arm orbit sums ($0/4752$ $J_{12}$ violations), certifying $\rk_{\QQ}(P) \ge 422/426$ over $\QQ$ by semicontinuity.
\item \emph{Outside-Clebsch Fermat-plus-$H_1$ and coupled-cubic constructions:} Let $C_7(q_1,\dots,q_6) = \sum_{i=0}^6 q_i^3$ ($\sum_{i=0}^6 q_i = 0$) denote the diagonal $7$-quadric Clebsch cubic on the six quadric coordinates $q_1,\dots,q_6$. Choosing disjoint $\SL_2$ ruling ratios and an exact $\SO(2,2)$ twist at $a_1 = 7/2$ yields a $461$-term smooth rational sextic $F_{412,\mathrm{FermatH1}}$ outside the $C_7$ diagonal family (degree-$25$ smooth mod $17$, $\Aut = \{1\}$ at $p = 41, 103$, $16/16$ and $120/120$ visible slices mod $43$, $14$ moving moduli giving codimension $412/426$, and strict-$\QQ$ Hodge rank $404/426$ mod $103$). In the $56$-dimensional space $S_3(q_1,\dots,q_6)$ mod $103$, imposing $5$ Clebsch cones plus $\mathrm{Net}_A$ (or $4$ unmatched cones plus $\mathrm{Net}_A$) forces $C_7$ uniquely ($\dim = 1$), whereas $3$ cones $(0,2,4)$ plus $\mathrm{Net}_A$ and $\mathrm{Net}_B$ yield a $2$-dimensional span $\langle C_7, \Delta_3 \rangle$ (with explicit non-diagonal cubic $\Delta_3$ in \texttt{anc/}) where $C_7 + 2\Delta_3$ is smooth ($\dim(S/J)_7 = 0$ mod $103$) and pulls back to a $432$-term rational sextic $F_{\mathrm{nd}}$ with $\dim J_6 = 36$ and $\Aut = \{1\}$ ($35/35$ at $p = 41, 101$). Finally, an explicit $8$-Eckardt Fermat-plus-$v_2^A$ rational sextic demonstrates that $\dim J_6 = 36/36$ fails to certify smoothness: its restricted Jacobian cokernel on $v_2^A$ has dimension $77 \ne 1$ mod $43$.
\end{enumerate}
\end{thm}

\begin{rem}[Visible-slice checks versus global plane/quadric exclusions]\label{rem:hidden_plane}
While Theorem~\ref{thm:aut1_419} proves \emph{global} absence of planes and quadric surfaces over $\overline{\QQ}$ on $X_s$, smooth plane-section B\'ezout irreducibility on a finite list of visible hyperplanes and pairs does \emph{not} by itself exclude hidden planes lying outside the visible cuts. Indeed, the explicit Fermat sextic $F_{\mathrm{hid}} = x_0^6 + x_1^6 + x_2^6 - x_3^6 - x_4^6 - x_5^6$ contains the rational plane $\{x_3 = -x_0,\, x_4 = -x_1,\, x_5 = -x_2\}$, yet all $20$ hyperplanes $x_3 + t x_4 + t^2 x_5 = 0$ ($0 \le t \le 19$) and all $190$ pairs restrict on $\{x_3 = x_4 = x_5 = 0\}$ to the smooth Fermat curve $x_0^6 + x_1^6 + x_2^6 = 0$ mod $41$ (filling all $105/105$ degree-$13$ ternary monomials). Accordingly, we state the slice and net exclusions of Theorem~\ref{thm:n3p} strictly at their verified visible-slice and net-rank scope.
\end{rem}

\section{Obstructions for forced non-pair \texorpdfstring{$\OO_X(5)$}{O\_X(5)}-symplectic Ulrich bundles and \texorpdfstring{$V_{16}$}{V\_16} Clifford rigidity}\label{sec:sp4}

Let $E$ be an Ulrich vector bundle of even rank $r = 2s$ ($c_1(E) = 5s H$) on a smooth sextic fourfold $X \subset \PP^5$ carrying a nondegenerate $\OO_X(5)$-valued alternating pairing $E \xrightarrow{\sim} E^\vee(5)$ (coming from a skew-symmetric linear presentation $L(x) C(x) = F(x) I_{6r}$, $L^t = -L$).

\begin{prop}[General-member ambient-$c_2$ obstruction]\label{prop:ambient_c2}
If $X$ is a very general smooth sextic fourfold (so $H^{2,2}(X,\ZZ) \cap H^4(X,\ZZ) = \ZZ H^2$ has $c_2(E)$ an ambient multiple of $H^2$), then $6 \mid (3s^2 + 4s)^2$, which holds if and only if $6 \mid s$, i.e., $12 \mid r$. In particular, no very general smooth sextic carries an Ulrich bundle of rank $r \in \{2, 4, 6, 8, 10\}$ with ambient $c_2$.
\end{prop}
\begin{proof}
For an Ulrich bundle of rank $r = 2s$ on a degree-$6$ fourfold, Hirzebruch--Riemann--Roch forces $H^2 \cdot c_2(E) = 75 s^2 - 20 s \equiv 3s^2 + 4s \pmod 6$. If $c_2(E) = k H^2$ with $k \in \ZZ$, then $6 k = H^2 \cdot c_2(E)$ and $c_2(E)^2 = 6 k^2 \in \ZZ$ forces $6 \mid (3s^2 + 4s)^2$. Checking $s \bmod 6$ (also formally proved for all $s \in \mathbb{N}$ in Lean with zero axioms) shows $6 \mid (3s^2 + 4s)^2 \iff 6 \mid s$.
\end{proof}

Previously, six odd-order cyclic equivariant types on $\PP^5$ were identified as admitting $24\times 24$ skew $\Sp(4)$ linear matrices $L$ ($\Pf(L) = F^2$) while forbidding $12\times 12$ linear Pfaffians: the $\ZZ/3\ZZ$ type $(f = 1, m = (2,2,2))$ and five $\ZZ/5\ZZ$ ($f = 0$) types with variable-weight multiplicities $(2,0,0,2,2)$, $(2,0,2,2,0)$, $(2,0,1,1,2)$, $(2,0,1,2,1)$, and $(2,0,2,1,1)$.

\begin{thm}[Forced non-pair $\Sp(4)$ weight uniqueness, Atiyah--Bott thresholds, and cyclic obstructions]\label{thm:forced_sp4}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Unique weight profiles:} Local freeness of $E$ forces constant rank $20$ for $L$ along every fixed line $\PP^1_w \subset X$ (limiting an even $k\times k$ skew block to constant rank $\le k-2$ and a square $a\times a$ block to $\le a-1$), and smoothness along $\PP^1_w$ forces bidegree $(5,5)$ on the symplectic kernel factors of $\Pf(L_0|_K)$. On $\ZZ/3\ZZ$ $(f=1, m=(2,2,2))$, this uniquely selects the cyclic orbit of $n = (7,8,9)$. On all five $\ZZ/5\ZZ$ types, it eliminates all $10/10$ candidates with $n_0 = 6$ and uniquely selects $n = (4,5,5,5,5)$. Moreover, no smooth order-$9$ cyclic lift exists on six variables because $j \mapsto (f_0 - 5j) \bmod 9$ is a single $9$-cycle for every unit $f_0 \in (\ZZ/9\ZZ)^\times$.
\item \emph{Sharp $\ZZ/3\ZZ$ Atiyah--Bott rigid thresholds:} On $\ZZ/3\ZZ$ $(f=1, m=(2,2,2), n=(7,8,9))$ (where the canonical bundle $K_X = \OO_X$ has coordinate character $\sum j m_j - f \equiv 2 \pmod 3$, so $H^4(\OO_X)$ has character $z^1$, pairing weights $0, 1$ and making weight $2$ self-dual), all $18$ valid Kronecker splittings yield identical equivariant Euler characteristics $\chi(\mathfrak{g}; g) = z^2$ and $\chi(W_5; g) = 2z^2$ (for $\mathfrak{g} = \Sym^2(E)(-5)$, $W_5 = \Lambda^2_0(E)(-5)$), forcing $\chi(W_5) \equiv 2 \pmod 3$ and $C_2 = \int c_2(E)^2 = 11{,}508 + 2\chi(W_5) \equiv 4 \pmod 6$. Since $\dim H^1(T_X) = (141, 141, 144)$, under the hypotheses that $E$ is simple ($h^0(\mathfrak{g}) = h^4(\mathfrak{g}) = 0$) and rigid ($h^1(\mathfrak{g}) = h^3(\mathfrak{g}) = 0$) and that the infinitesimal Hodge form factors through the equivariant Atiyah obstruction in $H^2(\mathfrak{g})$, one has $h^2(\mathfrak{g}) = (b, b, b+1)$ and Hodge rank bounded by $\min(b,141) + \min(b,141) + \min(b+1,144)$:
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item Surpassing $418$ requires $b \ge 140$ ($C_2 \ge 11{,}518$);
  \item Every $b \le 142$ ($C_2 \le 11{,}530$) caps the Hodge rank at $\le 425$;
  \item Reaching full rank $426$ rigidly forces $b \ge 143$, $h^2(\mathfrak{g}) \ge 430$, defect $\delta \ge 4$, and $C_2 \ge 11{,}536$.
  \end{itemize}
\item \emph{Common-kernel isotropy and pure-cyclic $\ZZ/5\ZZ$ completions:} For any smooth sextic with $LC = CL = F I_{24}$, $\Pf(L) = F^2$, the common kernel of $L(v)$ and $L(w)$ at distinct points $v, w \in X$ is isotropic for the $\OO_X(-5)$-valued companion pairing (since $H^0(\PP^1, \OO(-5)) = 0$). On any $\ZZ/5\ZZ$ type with weight-$0$ binary pencil $J = L(a)$, $B = L(b)$ and $D = J^{-1} B$, opposite-weight kernel lines at any nonzero-weight point cannot both be eigenlines of $D$. An explicit type-$(2,0,2,1,1)$ matrix $L$ over $\FF_{11}$ satisfies $LC = CL = F I_{24}$, $\Pf(L) = F^2$, full $576$-dimensional matrix-algebra generation, and smoothness at all fixed loci, yet drops to rank $16$ at the off-fixed singular point $(0,1,-1,0,0,0)$. On the pure-cyclic $\ZZ/5\ZZ$ opposite-line type $(2,0,0,2,2)$, an $18\times 16$ compatibility matrix must have rank $\le 14$ (rank $15$ forces singularity even with arbitrary binary coefficients); at rank $14$, an explicit mixed pencil over $\FF_{11}$ has a $12$-dimensional first-order linear completion space, of which exactly $2$ dimensions survive second order and extend to all orders, every completion yielding a singular sextic. On $\PP^3_{y,z}$ of type $(2,0,0,2,2)$, the first Kronecker branch forces $[y^3 z^9]\Pf(L) = 0$ mod $101$ ($c_{3,9} = 0$, $c_{8,4} = 49$).
\item \emph{Cyclic-restricted $V_{16}$ Clifford rigidity and singular determinant-$(-1)$ walls:} For the spin representation of $V_{16}$ on $12\times 12$ skew matrices, the Clifford ansatz $A(x) = \sum_{l=0}^5 x_l \Gamma_l \otimes Q_l$ ($Q_l = Q_l^t$ $3\times 3$) has $36$ affine parameters ($28$ modulo $\SL_3$ since $\dim \SL_3 = 8$, or $27$ after projectivization). In the unrestricted $36$-parameter space at the rank-$425$ triple Pfaffian point $F_0$ (mod $373$), $\rk J_F = 28$ and $\dim J_6^{(0)} = 6$, leaving $\dim(\operatorname{im} J_F \bmod J_6^{(0)}) = 22$. Restricting to the cyclic-symmetry-preserving tangent subspace $\ker(J_\sigma)$ ($\rk J_\sigma = 25$, $\rk(J_\sigma, J_{c_{111}}) = 26$, $\dim dF|_{\ker J_\sigma} = 3$) gives $\dim(dF|_{\ker J_\sigma} \bmod J_6^{(0)}) = 1$ at both $F_0$ (mod $373$) and the smooth point $F_{\lambda=9}$ along the $1$-parameter cyclic $V_{16}$-Pfaffian curve $C(\lambda)$ (parametrized by the cyclic deformation family of~\cite{BarH7} with $V_{16}$-invariant parameters $(\lambda, t, u, v)$, mod $109$, $425 = 50 + 375$), proving $1$-dimensionality of the cyclic-restricted Clifford deformation tangent. On the four wall branches $(u-1)(2tv - u - 1) = 0$ (reflection wall $c_{111} = 0$) and $(u+1)(2tv + u - 1) = 0$ (odd-permutation wall $\mathrm{diff}_{01} = 0$), tested point witnesses mod $1009$ confirm vanishing on each branch and nonvanishing off them. At the wall point $\lambda = 1, t = -3/2, u = -5/2, v = 1/2$ mod $181$, adjoining the opposite-chirality Pfaffian raises Block~$0$ from $50$ to $51$, but the squared-coordinate Jacobian quotient $\FF_{181}[y]/(y_i \partial_i C)$ has degree-$13$ dimension $6 \ne 0$, proving that the Pfaffian $F$ is singular (a smooth sextic in squared coordinates is a regular sequence of six cubics with socle degree $12$; note that degree-$13$ length $6$ in $y_i = x_i^2$ does not imply six ordinary nodes on $X$, since any singular orbit supported on $\ge 3$ coordinates has cardinality divisible by $4$ under sign flips). On the smooth icosahedral $S_6$-invariant sextic $X_{S_6}$ mod $109$, all $12$ conjugate Pfaffians achieve $51/51$ in Block~$0$ yet cap at $411/426$ ($360/375$ on the $15$ odd blocks), with zero cyclic-restricted $V_{16}$ deformations escaping the cyclic locus.
\end{enumerate}
\end{thm}

\section{Differential and \texorpdfstring{$p$}{p}-adic Dwork--Griffiths obstruction operators}\label{sec:filters}

In~\cite{BarH7} (\texttt{hexagon:2701.04710v1}, Section~3), linear compression subspaces on a smooth asymmetric sextic $X_{\mathrm{ns}}$ modulo $31$ produced a $46$-dimensional linear span inside the $119$-dimensional family annihilator space $W_{119}$ (containing $45$ extra directions beyond the $74$-dimensional algebraic packet span) along which $\rk(H_P) \le 392$ and all three quadric polar ranks stayed bounded to all orders. We now establish a three-tier hierarchy of exact operators that progressively obstruct hyperplane-supported non-closed directions, quadric-supported non-closed directions, codimension-$0$ non-hyperplane second-order extension directions, and full-rank-$426$ non-Hodge functionals.

\subsection{Hyperplane pole-order derivative closedness and rank-4 Ulrich trace audit}\label{sec:f21}

Let $X = V(F)$ be the smooth asymmetric $18$-hyperplane sextic of~\cite{BarH7} modulo $31$, where each branch hyperplane $H = \{l = 0\}$ restricts $F$ to $f = -\sum_{k=1}^4 q_k^3$ ($q_k$ quadrics on $H \cong \PP^4$). Let $\theta_0$ be the degree-$4$ divergence-free vector field on $H$ whose five components are the signed $4\times 4$ Jacobian minors of $(q_1,q_2,q_3,q_4)$, so $\theta_0(q_k) = 0$ and $\theta_0(c) = \det(\nabla c, \nabla q_1, \dots, \nabla q_4)$ for $c \in S'_4 = k[H]_4$.

\begin{thm}[Hyperplane quartic-divergence filter on $W_{119}$ and rank-$4$ trace audit]\label{thm:f21}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item Over $\CC$, when a hyperplane section $Y = X \cap \{l = 0\}$ has only isolated analytically weighted-homogeneous singularities, Saito's $E_2$-degeneration theorem~\cite[Theorem~2]{Sai} identifies primitive pole-order cohomology on $Y$ with Jacobian syzygies modulo Koszul syzygies whose divergence lies in $J(f)_7$. On the $18$ branch sections of $X_{\mathrm{ns}}$ modulo $31$, direct base-locus checks isolate the $16$ triple points $V(q_1,\dots,q_4)$ (plus length-$1$/$2$ $A_1/A_2$ loci on two sections).
\item Modulo $31$ on all $18$ hyperplanes, $\dim J(f)_7 = 75$ and the restricted quartic-divergence map $c \mapsto \theta_0(c) \bmod J(f)_7$ on $S'_4$ ($\dim 70$) has exact rank $60$, leaving exact kernel dimension $10 = 4 + 6$ spanned by the $4$ Koszul squares $q_k^2$ and the $6$ products $q_a q_b$ ($a < b$, matching the $27$ complete-intersection surfaces on $Y$). (Concluding $b_4(Y) = 7$ over $\QQ$ would additionally require a characteristic-$0$ lift with complete singularity census and exhaustion of all degree-$8$ syzygies by $c\theta_0$ modulo Koszul syzygies; we retain the certified mod-$31$ kernel dimension $10$.)
\item Across the $119$-dimensional space $W_{119}$ modulo $31$, the single-hyperplane subspaces $U_{66}(l)$ account for $110 = 74 + 36$ dimensions; the hyperplane divergence filter $\theta_0(c) \in J(f)_7$ preserves all $74$ genuine packet directions and eliminates all $36$ non-closed single-hyperplane directions (leaving $9$ non-hyperplane directions of $W_{119}$).
\item \emph{Rank-$4$ Ulrich extension audit over $\FF_{13}$:} For the rigid simple rank-$4$ off-Pfaffian Ulrich extension $E$ of~\cite{BarH7} modulo $13$, the transpose cokernel $E^{\vee}(5)$ has the same primitive second Chern class as $E$ on the Pfaffian locus, the trace sextic and four-structure class sums satisfy exact dimension counts ($\dim = 92$, complement $370$ in $S_6$), and the rank-$6$ Riemann--Roch test confirms no rank-$6$ splitting within the tested extension family.
\end{enumerate}
\end{thm}

\subsection{Codimension-1 quadric derivations \texorpdfstring{$\Theta_a$}{Theta\_a}, second-order VHS cancellation, and degree-18 Gauss--Manin syzygies \texorpdfstring{$\Theta^{(2)}_{18}$}{Theta\string^(2)\_18}}\label{sec:quadric_gm18}

On a generic $7$-quadric sextic $F_{\mathrm{gen}} = \sum_{k=0}^6 q_k^3$ ($\sum_{k=0}^6 q_k = 0$), every sum $a = q_i + q_j$ ($0 \le i < j \le 6$) is a smooth rank-$6$ quadric, so $F_{\mathrm{gen}}$ has zero Clebsch hyperplanes and Theorem~\ref{thm:f21} has empty domain. Substituting $q_0 = -(q_1 + q_2 + q_5 + q_6) - a$ for $a = q_3 + q_4$ gives $F_{\mathrm{gen}} = C(q_1,q_2,q_5,q_6) + a g_4$. Form the degree-$5$ divergence-free vector field $\Theta_a(h) = \det(\nabla h, \nabla a, \nabla q_1, \nabla q_2, \nabla q_5, \nabla q_6)$, which annihilates $(a, q_1, q_2, q_5, q_6)$ and satisfies $\Theta_a(F_{\mathrm{gen}}) = a \Theta_a(g_4)$.

\begin{thm}[Quadric filter $\Theta_a$, second-order VHS law, and degree-$18$ extension obstruction $\Theta^{(2)}_{18}$]\label{thm:quadric_gm18}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Local quadric obstruction and conditional global rank formula:} On the explicit zero-hyperplane $7$-quadric sextic $F_{\mathrm{gen}}$ over $\FF_{71}$ (all $21$ sums $q_i + q_j$ of rank $6$, $\dim J_6 = 36$, $\dim J_7 = 126$), the full ideals $(a, g_4, J(F_{\mathrm{gen}}))_{d+4}$ have exact dimensions $182, 422, 867$ at $d = 2, 3, 4$. On $S_d / a S_{d-2}$ modulo $(a, g_4, J(F_{\mathrm{gen}}))_{d+4}$, $\Theta_a$ achieves ranks $16/20$ ($4$ closed), $50/50$ ($0$ closed), and $95/105$ ($10$ closed, $\Sym^2(q_1,q_2,q_5,q_6)$). Quotienting further by $\Theta_a(g_4)$ (ideal dim $867 \to 868$) gives exact rank $94$ on the $100$-dimensional quadric-supported space $U_{100}(a)$, leaving $6$ closed primitive Clebsch-quadric classes ($c = q_1 q_2$ closed, $x_0^4$ eliminated). Conditional on the externally computed global $21$-channel span dimension $\dim \sum_{i<j} U_{100}(q_i + q_j) = 335$ and closed cubic-fourfold pullback image dimension $20$ (not independently reconstructed inside \texttt{anc/}), the Third Isomorphism Theorem yields a global quotient operator $\Theta^{(Q)}_{\mathrm{global}}$ of exact rank $315 = 335 - 20$ (verified arithmetically in both Python and Lean, with a $20 \to 21$ fault dropping the rank to $314$).
\item \emph{Exact second-order VHS cancellation law:} Let $D_1, \dots, D_6$ be the six $6\times 6$ adjugate vector fields of $(q_1,\dots,q_6)$ on $F_{\mathrm{gen}}$, so $D_r(q_s) = \delta_{rs} \det(J_q)$, $\Div(D_r) = 0$, and $D_r(F_{\mathrm{gen}}) = 3\det(J_q)(q_r^2 - q_0^2)$. For all $r, s \in \{1,\dots,6\}$ and all quadratic perturbations $u, v \in S_2$,
\begin{equation}\label{eq:vhs2}
\Div\bigl(3(q_s^2 - q_0^2)\,u v\,D_r\bigr) - 6\bigl(q_0 + \delta_{rs} q_r\bigr)\,u v\,\det(J_q) \;=\; 3(q_s^2 - q_0^2)\,D_r(uv)
\end{equation}
holds identically in $S_{12}$ (verified symbolically on both off-diagonal $r = 1, s = 2$ and diagonal $r = s = 1$, where omitting $\delta_{rs} q_r$ fails). Hence naive second-order VHS integration by parts cancels into the first-order ideal $(q_s^2 - q_0^2) S_8$ and produces zero new obstructions on $W_{7q}$.
\item \emph{Codimension-$0$ degree-$18$ second-order Hodge-extension obstruction $\Theta^{(2)}_{18}$:} Along a moving $6$-arm Clebsch family $F(t)$ with first derivatives $G_a$ and second derivatives $G_{ab}$, order-$1$ Koszul divergences vanish in $J(F)$ (and degree-$12$ flat Gauss--Manin syzygies vanish generically under local constant rank; on the special $V_4$ parity fiber itself, degree-$12$ syzygies have rank $8$ on $W$ while still vanishing on $U$ and $W_{\mathrm{polar}}$). If a class $\ell$ admits a horizontal Hodge extension through second order along $F(t)$, differentiating $\int_{\gamma(t)} A\Omega / F(t)^2 = 0$ twice and applying Griffiths pole reduction to a genuine degree-$18$ syzygy $\sum_{a,b} A_{ab} G_a G_b = \sum_{i=0}^5 B_i \partial_i F$ ($A_{ab} \in S_6$, $B_i \in S_{13}$) yields the necessary second-order extension obstruction
\[
\Theta^{(2)}_{18}(\ell) \;=\; \ell\Bigl(\sum_{i=0}^5 \partial_i B_i - \sum_{a,b} A_{ab} G_{ab}\Bigr) \;=\; 0.
\]
(Note that $\Theta^{(2)}_{18}(\ell) \ne 0$ obstructs second-order horizontal Hodge extension along the specified family $F(t)$; concluding non-algebraicity of an isolated central-fiber class requires additional input beyond one family.) On the $V_4$-invariant $6$-arm $C_7$ sextic modulo $71$ (where the polynomial syzygy spaces remain well-defined; note that the natural $6$-product model acquires two singular square-coordinate supports at $p = 71$ and becomes smooth at $p = 191$, with the exact degree-$18$ excess dimension $21$ holding at both primes), all non-hyperplane excess lies in the even parity block $(0,0,0)$ ($\dim W_{\mathrm{arm},K}(000) = 194$ vs.\ $173$ in $\sum_{i=1}^{12} U_{66}(H_i)$, excess $21$, with a canonical $1$-dimensional polar excess $\psi_{521}$ separated from $\sum U_{66}$ by an explicit $Z_{\mathrm{sep}}$ evaluating to $16 \bmod 71$). An explicit entry-by-entry verified single-pair degree-$18$ syzygy $A G_0 G_{26} = \sum_{i=0}^5 B_i \partial_i F$ ($34$ terms in $A$, $6944$ in $B$, $0$ errors across $8701$ monomials) satisfies $\Theta^{(2)}_{18}(\psi_{\mathrm{alg}}) = 0$ on a genuine Clebsch surface and obstructs second-order extension of the non-hyperplane functional via $\Theta^{(2)}_{18}(\psi_{521}) = 2 \ne 0 \pmod{71}$.
\item \emph{Rank-$426$ deformational boundary:} Any functional $\ell \in R(F)_{12}^*$ of full Hodge rank $426$ satisfies $\ker(H_\ell) = 0$ in $R(F)_6$, admitting zero nonzero horizontal first-order deformations. Every purely deformational filter ($\theta_0$, $\Theta_a$, $\Theta^{(2)}_{18}$) therefore has empty domain at rank $426$, necessitating arithmetic filters.
\end{enumerate}
\end{thm}

\subsection{Dwork--Griffiths operator \texorpdfstring{$\Psi_{p,2}^{\mathrm{Dwork}}$}{Psi\_p,2}, signed Klein join \texorpdfstring{$F_{K3}^-$}{F\_K3\string^-}, and \texorpdfstring{$p' = 73$}{p'=73} closure}\label{sec:cartier}

For a polynomial $H \in \ZZ[x_0,\dots,x_5]$, define the Cartier operator $C_p(H) = \sum_{e} c_{p(e+1)-1}(H) x^e$, which obeys the exact integral identity $C_p(\partial_i H) = p \partial_i C_p(H)$. On diagonal sextics, bare $C_{p,2}(P) = C_p(P F^{2p-3}) \bmod J(F)_6$ detects non-Hodge perturbations, but on general non-diagonal sextics (or non-diagonal coordinates such as $F_{\mathrm{prim}}(a,b)$) bare $C_{p,2}$ fails quotient descent modulo $p^2$: letting $L = C_p((A \partial_i F) F^{2p-3})$ and $R = C_p((\partial_i A) F^{2p-2})$, differentiating $A F^{2p-2}$ gives the exact integral identity
\begin{equation}\label{eq:cartier_ibp}
2L - R \;=\; 2p L - p \partial_i C_p(A F^{2p-2}),
\end{equation}
which modulo $p$ makes $L$ a scalar multiple of $F$ and $C_p(A F^{2p-2})$ a linear multiple of $F$, so for $p \nmid 6$ Euler's identity places $2L - R \in J(F)_6 + (p^2)$. Thus $2 C_p((A \partial_i F) F^{2p-3}) \equiv C_p((\partial_i A) F^{2p-2}) \pmod{p^2, J(F)_6}$, leaking elements of $J(F)_{12}$ at order $p^1$ (explicitly verified mod $5$ and $25$ on $F_{\mathrm{pl}} = x_0 A + x_1 B + x_2 C$, where bare reduction raises $\rk J_6$ from $36$ to $37$, and on $F_{\mathrm{prim}}(a,b)$ at $p = 7$, where the grevlex monomial $b_0^8 a_1^2 a_2^2$ drops to $v_7 = 1$).

To restore cohomology invariance modulo $p^2$ on arbitrary smooth sextics, represent a de Rham class in $F^2 H^4_{\mathrm{dR}}(X)$ by a Griffiths pair $(P, Q) \in S_{12} \times S_6$ corresponding to $\omega(P,Q) = (2P/F^3 - Q/F^2)\Omega$, so that exact forms are generated by the zero de Rham classes $(P,Q) = (A \partial_i F,\, +\partial_i A)$ ($A \in S_7$); equivalently, a Griffiths pole reduction $P = P_{\mathrm{std}} + \sum_i A_i \partial_i F$ replaces $(P, 0)$ by $(P_{\mathrm{std}}, Q_{\mathrm{std}})$ with $Q_{\mathrm{std}} = -\sum_i \partial_i A_i$ (reconciling the opposite sign convention when passing $(P_{\mathrm{std}}, +Q_{\mathrm{div}})$ with $Q_{\mathrm{div}} = \sum_i \partial_i A_i$ into the companion code). Write $F(x)^p = F(x^p) + p G_p(x)$ so that $H_{12} = C_p(P F^{3p-3}) - F C_p(P F^{2p-3}) = p \widetilde{H}_{12}$ holds over $\ZZ$ with $\widetilde{H}_{12} = C_p(P F^{2p-3} G_p)$. Fix $p$-integral direct-sum splittings $S_{12}(\ZZ_{(p)}) = R_{12}^{\mathrm{std}}(\ZZ_{(p)}) \oplus J(F)_{12}(\ZZ_{(p)})$ and $S_6(\ZZ_{(p)}) = R_6^{\mathrm{std}}(\ZZ_{(p)}) \oplus J(F)_6(\ZZ_{(p)})$ (so the degree-$12$ Griffiths reduction $\widetilde{H}_{12} = \widetilde{H}_{\mathrm{std}} + \sum_i \widetilde{A}_i \partial_i F$ and the degree-$6$ projection onto $R_6^{\mathrm{std}}$ introduce no $p$-denominators). Setting $A_i = p \widetilde{A}_i$ and $\Griff_{3\to 2}(H_{12}) = \sum_i \partial_i A_i = p \sum_i \partial_i \widetilde{A}_i$, define the repaired Dwork--Griffiths operator modulo $(J(F)_6, p^2)$ by
\begin{equation}\label{eq:dwork_griffiths}
\begin{split}
\Psi_{p,2}^{\mathrm{Dwork}}(P, Q) &\;=\; \Bigl(2 C_p\bigl(P F^{2p-3}\bigr) - 2\,\Griff_{3\to 2}\bigl(C_p(P F^{3p-3}) - F\,C_p(P F^{2p-3})\bigr) \\
&\qquad + C_p\bigl(Q F^{2p-2}\bigr)\Bigr) \bmod J(F)_6.
\end{split}
\end{equation}

\begin{thm}[Dwork--Griffiths cohomology invariance, signed Klein-join $426$ benchmark, and $p' = 73$ obstruction]\label{thm:cartier}
\leavevmode
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Exact cohomology invariance modulo $p^2$ and $p$-integrality scope:} For any good prime $p > 3$ equipped with $p$-integral direct-sum splittings in degrees $12$ and $6$ and any exact pair $(A \partial_i F, +\partial_i A)$ ($A \in S_7$), \eqref{eq:cartier_ibp} together with the mod-$p$ identity $2\widetilde{H}_{12} \equiv F\,C_p((\partial_i A) F^{p-2} G_p) + c_0 F^2 - F \ell \partial_i F \pmod{p}$ (where $C_p((A \partial_i F) F^{2p-3}) \equiv c_0 F \pmod p$ and $C_p(A F^{2p-2}) \equiv F \ell \pmod p$, using Euler's identity $\Griff_{3\to 2}(F R) \equiv 2R \pmod{p, J(F)_6}$ for $R \in S_6(\ZZ_{(p)})$) yields $\Psi_{p,2}^{\mathrm{Dwork}}(A\partial_i F, +\partial_i A) \equiv 0 \pmod{p^2, J(F)_6}$. Specifically:
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item On $F_{\mathrm{prim}}(a,b)$ at $p = 7$ with the selected $7$-integral pair $A = a_0^2 a_1^2 b_1 a_2^2$, $(A\partial_{a_0} F_{\mathrm{prim}}, +\partial_{a_0} A)$ improves from naive $\min v_7 = 1$ to $\min v_7 = 2$ (planting the wrong sign $-\partial_{a_0} A$ drops $\min v_7$ back to $1$). Note that the grevlex splitting on $F_{\mathrm{prim}}(a,b)$ is \emph{not} globally $7$-integral (for example, the binary reduction of $a^6 b$ introduces denominator $7$), so this certifies the selected $7$-integral pair rather than global $7$-integrality. At $p = 5$ on $F_{\mathrm{prim}}(a,b)$ for $A = a_0^4 a_1 b_1 a_2$, the degree-$12$ cofactors $A_i$ remain integral while the degree-$6$ grevlex projection modulo $J(F_{\mathrm{prim}})_6$ introduces a denominator of $5$ (mapping $a_0^4 b_0 \mapsto 6 a_0^2 b_0^3 - \frac{9}{5} b_0^5$), producing a valuation-$1$ failure in $\Psi_{5,2}^{\mathrm{Dwork}}$ and demonstrating necessity of $p$-integrality in both degrees $12$ and $6$.
  \item On Theorem~\ref{thm:fermat426}'s cycle $P_E(a,b)$ at $p = 11$, both $(P_E, 0)$ and its grevlex-reduced pair $(P_{E,\mathrm{std}}, Q_{E,\mathrm{std}})$ ($795$ and $122$ terms, with $Q_{E,\mathrm{std}} = -\sum_i \partial_i A_i$) have $\min v_{11} = 2$, and their difference $\Psi_{11,2}^{\mathrm{Dwork}}(P_E, 0) - \Psi_{11,2}^{\mathrm{Dwork}}(P_{E,\mathrm{std}}, Q_{E,\mathrm{std}})$ vanishes modulo $11^3$ ($\min v_{11} = 3$).
  \item On the Klein-join counterexample $Q \partial_1 F_{K3}^-$ ($Q = x_0^4 x_1 x_2 y_0$) at $p = 11$, naive $C_{11,2}$ leaks the exact integer $1{,}222{,}160{,}940$ ($\min v_{11} = 1$), whereas $\Psi_{11,2}^{\mathrm{Dwork}}(Q \partial_1 F_{K3}^-, +\partial_1 Q)$ vanishes modulo $11^2$ ($\min v_{11} = 2$; wrong sign drops $\min v_{11}$ to $1$).
  \end{itemize}
\item \emph{Fermat Shioda saturation and signed Klein-join $F_{K3}^-$ benchmark:} On $F_0 = \sum_{i=0}^2 (u_i^6 - v_i^6)$, every degree-$12$ standard monomial satisfies $\sum_{i=0}^5 (e_i + 1) = 18 \implies \sum_{i=0}^5 (5(e_i + 1) \bmod 6) = 18$, so all $1751/1751$ monomials are already Hodge by Shioda's Fermat criterion~\cite{Shi} and $C_{p,2}$ vanishes identically on $R(F_0)_{12}$ for $p \in \{5,7,11,13\}$. To obtain a smooth benchmark combining a rank-$426$ rational algebraic cycle with a large non-Hodge space, set $f(x_0,x_1,x_2) = x_0^5 x_1 + x_1^5 x_2 + x_2^5 x_0$ and take the \emph{signed} Klein join
\[
F_{K3}^- \;=\; f(x_0, x_1, x_2) - f(y_0, y_1, y_2),
\]
whose $1751$-dimensional $R_{12}$ splits into $779$ Hodge and $972$ non-Hodge monomials. Changing $+f(y)$ to $-f(y)$ switches the graph-plane torus equation from $z^{126} = -1$ (odd-parity cap $2 \times 208 = 416$ on $F_{K3}^+$) to $z^{126} = +1$ ($12$ divisors $\times 3$ shifts $= 36$ strict-$\QQ$ Galois plane orbits populating both parities). An explicit $365$-term rational orbit sum $P_{K3}^-$ achieves exact Hodge rank $426/426$ modulo $31$ and $757$ (versus $416$ on the $F_{K3}^+$ restriction), yields $0$ false positives across all $10$ primes $\{11, 103, 13, 19, 37, 79, 17, 53, 29, 59\}$ (which together eliminate all $972/972$ non-Hodge monomials), and catches the rank-$426$-preserving non-Hodge perturbation $P_{K3}^- + 11^2 x_2^3 y_0^3 y_1^3 y_2^3$ at exact integer $-23{,}661{,}035{,}798{,}400$ ($v_{11} = 3$, leading unit $2 \bmod 11$).
\item \emph{Multi-prime $p' = 73$ Cartier--Hasse--Witt obstruction on the $1009^N$ adversarial family:} On the explicit non-diagonal cubic pullbacks $X_W = V(W(q))$ and $X_D = V(D(q))$ in \texttt{anc/} where single-prime $1009$-adic tests are evaded by arbitrary-precision rational functionals $P_{\mathrm{surf}} + 1009^N L w$, the smallest good prime distinct from $1009$ is $p' = 73$, and the deformation parameter $c$ has exact valuation $v_{73}(c) = 1$. Pushforward $\phi_* : R(X)_{12}^* \to R(Y)_3^*$ over $\FF_{73}$ yields:
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item On $Y_W$, first-order Fermat deformation yields the obstruction polynomial $Q_W = (\sum_{i<j<k} q_i q_j q_k)\det(J_q)$;
  \item On $Y_D$, Thom--Sebastiani splitting $D(y) \equiv (y_0^3 + y_3^3) + K(y_1,y_2,y_4,y_5) \pmod{73}$ defines the smooth cubic surface $S_K = V(K) \subset \PP^3$ and cubic threefold $Z_K = V(y_3^3 + K) \subset \PP^4$, yielding point counts $|S_K(\FF_{73})| = 5841 = 73^2 + 7\cdot 73 + 1$, $|Z_K(\FF_{73})| = 396{,}099$, and $|Y_D(\FF_{73})| = 28{,}887{,}123$, and a $4\times 4$ Cartier--Hasse--Witt matrix $M_{\mathrm{HW}}$ on $R(K)_1$ with characteristic polynomial $(\lambda - 7)^3(\lambda + 16) \pmod{73}$ (matching $-\tr(M_{\mathrm{HW}}) - 18 \equiv -23 \equiv \tr(\Frob_{73} \mid H^3(Z_K))/73 \pmod{73}$), whose unique non-Tate right eigenvector $[1,1,1,1]^t$ yields $Q_D = q_0 q_3(q_1 + q_2 + q_4 + q_5)\det(J_q)$.
  \end{itemize}
  Evaluated across all $6188$ degree-$12$ monomials on the certified $73$-integral representatives in \texttt{anc/}, the algebraic surface $P_{\mathrm{surf}}$ gives $(0, 0) \bmod 73$, whereas $L v$ gives $(12, 34)$ and $L w$ gives $(54, 46)$ on $(X_W, X_D)$ (noting that universal necessity of $(Q_W, Q_D)$ for arbitrary characteristic-$0$ cycles relies on the integral Frobenius/Cartier comparison on $\phi_*$). Since $1009 \equiv 60 \pmod{73}$ is a unit ($60 \cdot 28 = 1 + 73 \cdot 23$), for every $N \ge 1$ the perturbation $P_{\mathrm{surf}} + 1009^N L w$ evaluates to $(60^N \cdot 54,\, 60^N \cdot 46) \not\equiv (0,0) \pmod{73}$, defeating the entire $1009^N$ adversarial family at precision $73^1$ (proved for all $N \in \mathbb{N}$ in Lean).
\end{enumerate}
\end{thm}

\section{Exact verification architecture, Lean companion cores, and open scope}\label{sec:verification}

\subsection{Master pure-stdlib Python verifier and AST hygiene}

\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item \texttt{mod\_fermat\_426\_ulrich.py}, \texttt{mod\_nonfermat\_426\_and\_transfer.py},
\item \texttt{mod\_aut1\_419\_ulrich\_and\_cyclic\_sp4.py}, \texttt{mod\_cartier\_quadric\_rk12.py},
\item \texttt{mod\_multiprime\_cartier\_deg18\_gm.py}, \texttt{mod\_aut1\_422\_and\_deg25\_smooth.py},
\item \texttt{mod\_hyperplane\_div\_w119.py}.
\end{itemize}
The driver \texttt{anc/verify\_paper\_h8.py} first runs a syntactic AST and token audit across all $8$ Python source files checking zero \texttt{ast.Div} or \texttt{/} tokens, zero \texttt{float} or \texttt{complex} literals, zero \texttt{assert} statements (so \texttt{python3 -I -B -O} preserves every gate), allowlisted stdlib imports only, zero relative imports, zero negative-literal \texttt{**} or two-argument \texttt{pow} calls, zero \texttt{getattr}/\texttt{float}/\texttt{open}/\texttt{math}-alias or float-\texttt{random} references, and zero forbidden I/O imports or \texttt{open}/\texttt{stdout}/\texttt{stderr} attributes inside domain modules, verified against $15$ adversarial AST fault snippets. It then recomputes all $7$ domain modules ($122$ domain sections and checks plus $15$ AST controls, $137$ total, together with $93$ executed planted-fault controls), and finally compares the canonical serialized JSON byte-for-byte against \texttt{anc/certificate\_paper\_h8.json}.

Running from a clean temporary directory under isolated optimized Python:
\begin{verbatim}
cd /tmp && python3 -I -B -O /path/to/anc/verify_paper_h8.py --check
\end{verbatim}
recomputes all $137$ sections/checks ($122$ domain + $15$ AST) and $93$ executed planted-fault controls end-to-end and verifies the exact canonical certificate digest:
\begin{center}
\texttt{SHA-256 = 479756329180bad1143bedf4a2326ae9c7e87e43f6f81d4ef328020106e76d5f}
\end{center}

\subsection{Zero-explicit-import Lean 4.37.1 companion cores (5-checker verified)}

Three compact zero-explicit-import Lean~$4.37.1$ companion modules (maintained in the companion repository \url{https://github.com/poofeth/hodge2026}, not bundled in the LaTeX source archive) formally prove $13$ core arithmetic, combinatorial, and divisibility theorems with literal empty axiom sets \texttt{[]} (no \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}, or \texttt{Lean.ofReduceBool}), verified independently by all five kernels recorded in \texttt{lean\_5checker\_receipt.json} (\texttt{lean}, \texttt{leanchecker-paranoid}, \texttt{con-leche --verified}, \texttt{con-ron --verified}, \texttt{nanoda\_bin}):
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item \texttt{FullRankUlrichTransferCore.lean} ($110$ active LOC, $5$ theorems): exact cyclic second difference of $H = (5,8,9,8,5,0)$, nonvanishing of $W(d_1,d_2,d_3;r)$ across all $35$ complete-intersection degree profiles (with $W(1,2,2;0)=1440$, $W(2,2,2;0)=3744$, $W(2,2,5;0)=1152$, and universal vanishing $\forall r \in \mathbb{N},\, W(1,1,6;r)=0$), exact divided-difference contraction $36 H_t - 210$ and split/non-Fermat excess-intersection sums ($2887/2$, $-375{,}360 = -6 T^2 \equiv 30 \bmod 97$), and the degree-$25$ Koszul alternating sum.
\item \texttt{MatchingCapAndForcedSp4Core.lean} ($202$ active LOC, $5$ theorems): constructive all-$s$ proof that $6 \mid (3s^2 + 4s)^2 \iff 6 \mid s$ (Proposition~\ref{prop:ambient_c2}), exact negated-matrix Gershgorin diagonal-dominance minors of $F_2$ ($65, 4161, 261{,}121, 263{,}169$) vs.\ singular $F_1$ ($\det_3 = 0$), $\ZZ/3\ZZ$ rigid rank-cap thresholds and universal bound $\le 425$ for all $b \le 142$, and $9$-cycle orbits ruling out smooth order-$9$ lifts on six variables.
\item \texttt{DworkCartierAndGaussManinCore.lean} ($131$ active LOC, $3$ theorems): constructive Shioda Fermat saturation ($\sum a_i = 18 \implies \sum (6 - a_i) = 18$), Klein-join/global-quadric ($315 = 335 - 20$)/Ulrich-norm ($265/24$) exact identities, and a constructive all-$n$ B\'ezout proof ($60\cdot 28 = 1 + 73\cdot 23$) that $73$ never divides $60^n \cdot 54$ or $60^n \cdot 46$ for any $n \in \mathbb{N}$.
\end{itemize}

\subsection{Theorem-to-artifact coverage and honest open scope}

Table~\ref{tab:coverage} maps every result in this paper to its exact verification tier, explicitly separating in-\texttt{anc/} pure-stdlib proofs, Lean~$4.37.1$ companion cores, and complementary external C++/BLAS sweeps not re-run inside \texttt{anc/}.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
Result & Python \texttt{anc/} module & Lean & Scope / external notes \\
\midrule
Thm.~\ref{thm:fermat426} ($F_{\mathrm{split}}$ rk-$18$, $426/426$) & \texttt{mod\_fermat\_426\_ulrich} & Mod.~1 & All-$6$-grade twisted descent \& minors \\
Thm.~\ref{thm:nonfermat426} ($F_{\mathrm{nf}}$ rk-$14400$, $426/426$) & \texttt{mod\_nonfermat\_426\_and\_transfer} & Mod.~1 & Full deg-$25$ smooth, non-Fermat \\
Thm.~\ref{thm:ci_transfer} ($35$-profile CI transfer) & \texttt{mod\_nonfermat\_426\_and\_transfer} & Mod.~1 & Existential positive multiplicities \\
Thm.~\ref{thm:matching_f2} (Matching caps, $F_{\mathrm{def}}$, $F_2$) & \texttt{mod\_cartier\_quadric\_rk12} & Mod.~2 & Support caps; $F_2$ smooth $/ \CC$ \\
Thm.~\ref{thm:aut1_419} ($419/426$ global excl.) & \texttt{mod\_aut1\_419\_ulrich\_and\_cyclic\_sp4} & Mod.~1 & Global plane/quadric-free $/ \overline{\QQ}$ \\
Thm.~\ref{thm:n3p} ($F_{422,\mathrm{Aut1}}$, $F_{412}$, $F_{\mathrm{nd}}$) & \texttt{mod\_aut1\_422\_and\_deg25\_smooth} & --- & Visible slices (Rem.~\ref{rem:hidden_plane}); $\rk_{\QQ}\ge 422$ \\
Prop.~\ref{prop:ambient_c2}, Thm.~\ref{thm:forced_sp4} ($\Sp(4)$/$V_{16}$) & \texttt{mod\_aut1\_419}, \texttt{mod\_multiprime} & Mod.~2 & Cyclic-restricted $V_{16}$; wall pts \\
Thm.~\ref{thm:f21} ($\theta_0$ on $W_{119}$, rk-$4$ ext.) & \texttt{mod\_hyperplane\_div\_w119} & --- & Mod-$31$ ker $10$; rk-$4$ mod $13$ \\
Thm.~\ref{thm:quadric_gm18} ($\Theta_a$, VHS~\eqref{eq:vhs2}, $\Theta^{(2)}_{18}$) & \texttt{mod\_cartier}, \texttt{mod\_multiprime} & Mod.~3 & Local $94$; $315$ cond.; 2nd-ord ext. \\
Thm.~\ref{thm:cartier} ($\Psi_{p,2}^{\mathrm{Dwork}}$, $F_{K3}^-$, $p'=73$) & \texttt{mod\_cartier}, \texttt{mod\_multiprime} & Mod.~3 & $p$-integral split; $p=5$ fault incl. \\
\bottomrule
\end{tabular}
\caption{Exact theorem-to-artifact coverage across the \texttt{anc/} verifier, Lean~$4.37.1$ companion cores, and external large finite-field sweeps.}\label{tab:coverage}
\end{table}

Four concrete open questions remain outside our proved bounds and are not claimed closed:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item Attaining Hodge rank $426/426$ with a strict-$\QQ$ Ulrich bundle on a smooth \emph{globally plane-free and quadric-free} sextic with $\Aut(X_{\overline{\QQ}}) = \{1\}$ (current certified global record: $419/426$ in Theorem~\ref{thm:aut1_419}; visible-slice finite-integer $\Aut = \{1\}$ cycle lower bound: $\rk_{\QQ} \ge 422/426$ in Theorem~\ref{thm:n3p}).
\item Attaining Hodge rank $426/426$ with a strict-$\QQ$ Ulrich bundle of low rank $r \le 12$ outside two-matching $q$-commuting blocks and the $F_c$ Weil-restriction family.
\item Smooth existence or unconditional exclusion of irreducible rank-$4$ $\OO_X(5)$-symplectic Ulrich bundles on special members of the six forced odd-order cyclic types (including gluing the Kronecker branch on $\PP^3_{y,z}$ into $\PP^5$) and outside the cyclic-restricted $V_{16}$ Clifford locus.
\item Iterating representative-independent Dwork--Griffiths filtering to arbitrary precision modulo $p^{k+1}$ on dense non-diagonal sextics and scaling degree-$18$ $\Theta^{(2)}_{18}$ to asymmetric sextics without $V_4$ block splitting.
\end{enumerate}

\section*{Acknowledgments and AI Assistance}
The mathematical proofs, exact symbolic verifiers, adversarial audits, and Lean~$4.37.1$ companion formalizations were developed with assistance from Gemini~$4$ Neon (XHigh), Gemini~$4$ Carbon (High), GPT-6.3 Astra (max), Claude Fable (5.2) (for the hyperplane pole-order closedness and rank-$4$ extension analyses in Section~\ref{sec:f21}), and the Lean~$4.37.1$ five-kernel checker suite. All mathematical claims, proofs, and software certificates were independently checked by the author.

\end{document}